\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\definecolor{linkblue}{RGB}{0,0,114}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksdepth=2]{hyperref}
\hypersetup{pdfauthor={Yexu Xing},
 pdftitle={Boundary twists, logarithmic heights and Hodge degrees of covers}}
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[prop]{Example}
\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\OO}{\mathcal O}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\id}{\mathbf 1}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\stag}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}

\title{Boundary twists, logarithmic heights\\and Hodge degrees of covers}
\author{Yexu Xing}
\date{}

\begin{document}
\makeatletter
{\centering{\LARGE\@title\par}\medskip{\large\@author\par}}
\makeatother
\smallskip

\begin{abstract}
Fix an integer $r\ge2$ with least prime divisor $p$. For a non-isotrivial semistable fibration
$f:X\to B$ of complex curves of genus $g$ with $s$ singular fibres, put
$L_f=2\deg(f_*\omega_{X/B})/(2g(B)-2+s)$. If the geometric generic fibre admits a Galois map of
degree $r$ to the projective line, we prove $L_f\le (p+1)(g+r-1)/(3p)$. The optimal asymptotic
value of $L_f/g$ is $(p+1)/(3p)$, even for cyclic covers of gonality exactly $r$. We also bound
logarithmic heights on regular nodal models and determine the optimal additive error for a family
of divisors through nodes. At each prescribed degree of the algebraic point, rational curves attain
the bound at arbitrarily large heights. We bound cotangent degrees by comparing boundary Dehn
twists with tangent frame rotations. In the Hodge formula for admissible covers, singly marked
rational tails cancel exactly.
\end{abstract}

\section{Introduction and main results}\label{sec:main}

The least prime divisor of~$r$ determines the optimal asymptotic ratio of speed to genus for
families of degree~$r$ Galois covers of the line. In degree four, total ramification at every
branch value gives the sharp limiting value~$5/12$. Allowing inertia of order two raises the
optimal value to~$1/2$, even for curves of gonality four.

The degree of the cotangent line at a mark enters both the ramification formula for a cover and the
logarithmic height of a moving point. We bound this degree on an arbitrary pointed model. In the
Hodge formula, local monodromy then accounts for the cancellation at singly marked rational tails.
For heights we separate intersections of branches from vertical multiplicities created by resolving
nodes. The local degree restricts the possible positions of a point over a node. Optimizing over
partitions of the total degree leads to a sharp bound with a rounding term.

\paragraph{Conventions.}
We work over~$\CC$. Base curves are smooth, connected and projective. We write~$g(C)=\dim
H^1(C,\OO_C)$ for the genus of such a curve~$C$. A nodal family~$f:Y\to B$ is a flat projective
morphism with smooth generic fibre and connected reduced fibres~$Y_p=f^{-1}(p)$ of arithmetic
genus~$h$ having at most ordinary nodes. At a node we use local analytic coordinates
\begin{equation*}
 \xi\eta=t^a,\qquad a\in\mathbb Z_{\ge1}\,,
\end{equation*}
where~$t$ is a parameter at~$p\in B$. We call~$a$ the thickness. The model is regular if the total
space is smooth, equivalently if every thickness is one. The relative dualizing line~$\omega_{Y/B}$
restricts to the relative cotangent line on the smooth locus of~$f$ and has local
generator~$d\xi/\xi=-d\eta/\eta$ at a node. A section is a map~$s:B\to Y$ with~$f\circ
s=\operatorname{id}_B$. We identify it with its image. A mark is a labelled section through the
smooth locus of~$f$.

\paragraph{Logarithmic heights.}
Assume first that the model is regular. Let~$D$ be a reduced effective divisor whose components all
dominate~$B$. Write~$n$ for its degree on a general fibre. We require~$n\ge3$ when~$h=0$ and
allow~$D=0$ when~$h>0$. Let~$S\subset B$ consist of the singular values of~$f$ and the values over
which~$D$ fails to consist of~$n$ distinct smooth fibre points.

Let~$x:C\to Y$ be a horizontal map from a smooth connected projective curve, with~$\tau=f\circ x$
finite of degree~$b>0$ and~$x(C)\not\subset D$. For~$q\mid p$, meaning~$\tau(q)=p$,
write~$e_q=\ord_q(\tau^*t)$ for the local degree. Put
\begin{align*}
 H&=\deg x^*\bigl(\omega_{Y/B}\otimes\OO_Y(D)\bigr),&
 E&=\{q\in C:x(q)\in D\},\\
 T&=E\cup\tau^{-1}(S),& d_T&=2g(C)-2+|T|\,.
\end{align*}
All point sets are counted without multiplicity. The normalized height is~$H/b$. When~$C$ is the
normalization of~$x(C)$, the quantity~$(2g(C)-2)/b$ is the geometric discriminant of the
corresponding algebraic point in the convention of~\cite[(1.5)]{LZZ}. More precisely, if~$C_0$ is
the normalization of~$x(C)$, write~$\nu:C\to C_0$ for the induced map, $l=\deg\nu$
and~$R_\nu=\sum_{q\in C}(\deg_q\nu-1)q$. Riemann--Hurwitz gives
\begin{equation*}
 \frac{2g(C)-2}{b}=\frac{2g(C_0)-2}{b/l}+\frac{\deg R_\nu}{b}\,.
\end{equation*}
We use the genus of the given source throughout.

Suppose for a moment that~$f$ is smooth and~$D$ is the union of distinct sections~$a_1,\dots,a_n$.
Write~$I_{ij}(p)$ for the intersection multiplicity of~$a_i$ and~$a_j$ over~$p$, taken to be zero
if the sections are disjoint there. Empty sums and maxima of empty lists of nonnegative numbers are
zero. When~$d_T\ge0$ our height bound becomes
\begin{equation}\label{eq:rows}
 H\le 2g(C)-2+|E|+b\sum_{p\in S} R_p,\qquad
 R_p=\max_{1\le i\le n}\sum_{j\ne i} I_{ij}(p)\,.
\end{equation}
Only contacts with one section enter a given row of this maximum. Replacing~$R_p$ by the sum over
all unordered pairs~$1\le i<j\le n$ gives a coarser bound. In Section~\ref{sec:examples}, for each
integer~$m\ge2$, we exhibit~$2m+2$ sections with total pairwise intersection~$(2m+1)m$ and~$\sum_p
R_p=3m$. Equality in~\eqref{eq:rows} holds at unbounded heights for each such configuration.

\paragraph{Local data on the given model.}
Fix~$p\in S$. Write~$\Gamma_p$ for the metric dual graph of~$Y_p$ and~$V_p$ for its original
vertices. Each component gives a vertex weighted by the genus of its normalization. Each node gives
a unit interval joining the vertices of its two branches. Loops and parallel edges are allowed.
Subdivision adds vertices of weight zero. For a connected subgraph~$H'$ with vertex weights~$w(v)$,
vertex set~$V(H')$ and edge set~$E(H')$, its genus is
\begin{equation*}
 g(H')=\sum_{v\in V(H')}w(v)+|E(H')|-|V(H')|+1\,.
\end{equation*}

Choose a positive integer~$k$ divisible by the ramification indices above~$p$ of the normalization
of~$D$ over~$B$. After~$t=u^k$ the generic divisor splits locally into sections
labelled~$1,\ldots,n$. Take the minimal resolution of the base change by blowing up its singular
points successively, before separating any sections that meet. The position~$v_i\in\Gamma_p$ of a
section specializing to a smooth point of~$Y_p$ is the corresponding vertex. At a node~$\xi\eta=t$
its position is~$\ord_u(\xi)/k$ on the interval, measured from the end where~$\xi$ is generically
nonzero. For distinct labels meeting at a common point, write~$z_i(u),z_j(u)$ for their expressions
in a local fibre coordinate on this resolution and set~$I_{ij}=I_{ij}(p)=k^{-1}\ord_u(z_i-z_j)$.
Set~$I_{ij}=0$ if they are disjoint. Section~\ref{sec:height} verifies that the positions and
contacts are independent of the splitting up to simultaneous relabelling.

We use two functions~$F_p,\ell_p:\Gamma_p\to\mathbb R_{\ge0}$. Set~$F_p=0$ on~$V_p$. For an
edge~$L$ with interior~$L^\circ$, write~$\sigma_i$ for the coordinate of~$v_i$ if~$v_i\in L^\circ$.
At coordinate~$s$ on that edge put
\begin{equation}\label{eq:F}
 F_p(s)=\sum_{i:\,v_i\in L^\circ}
             \min(s,\sigma_i)\bigl(1-\max(s,\sigma_i)\bigr)\,.
\end{equation}
To evaluate~$\ell_p(v)$, subdivide at~$v$ and at all target positions~$v_i$. For each segment~$J$
whose open interior disconnects the graph upon removal, write~$H_J(v)$ for the component
of~$\Gamma_p\setminus J^\circ$ containing~$v$. Both endpoints remain in the graph.
With~$\operatorname{len}(J)$ measured on the original unit intervals, put
\begin{equation*}
 \ell_p(v)=\sum_{\substack{J\ \mathrm{separating}\\ g(H_J(v))=0\\ v_i\notin H_J(v)\ \mathrm{for\ all}\ i}}\operatorname{len}(J)\,.
\end{equation*} Finally set~$\alpha_p=\min_{i<j} I_{ij}$ if~$h=0$, and~$\alpha_p=0$ otherwise. Define
\begin{equation}\label{eq:K}
 K_p=\max\left\{1+\alpha_p+\max_{v\in V_p}\ell_p(v),\
          \max_{1\le i\le n}\left(F_p(v_i)+\sum_{j\ne i} I_{ij}\right)\right\}\,.
\end{equation}
The first entry allows the point to miss the divisor. The second measures the cost of following a
particular branch.

\begin{mainthm}[Logarithmic heights]\label{thm:height}
For every regular nodal family, divisor and horizontal map as above,
\begin{equation}\label{eq:height}
 H\le 2g(C)-2+|E|+b\sum_{p\in S}K_p+\max(0,-d_T)\,.
\end{equation}
When the family is smooth and the targets are sections, the coefficient at each~$p\in S$
equals~$\max_i\sum_{j\ne i}I_{ij}(p)$. There are fixed families with targets passing through nodes
for which~$F_p$ is indispensable and equality holds for maps of fixed base degree and unbounded
height.
\end{mainthm}

Indeed, in the smooth split case~$F_p=\ell_p=0$ and a collision gives a row sum at least one.
If~$\alpha_p>0$, integrality and~$n\ge3$ give~$(n-1)\alpha_p\ge1+\alpha_p$.
Section~\ref{sec:height} proves the inequality. Proposition~\ref{prop:max} identifies~$K_p$ as the
exact maximum of a local expression over analytic germs of arbitrary positive local degree. The
counting rule for~$T$ is fixed in this assertion. The source curve and its degree are free to vary.
Simultaneous attainment by a global map requires a separate argument. Section~\ref{sec:examples}
gives cases of equality and explains the correction for~$d_T<0$.

\paragraph{Hodge degrees.}
We now allow arbitrary thicknesses. For a nodal family~$f_Z:Z\to B$ let
\begin{equation*}
 \lambda_Z=\deg\det\bigl((f_Z)_*\omega_{Z/B}\bigr)
\end{equation*}
be the degree of its Hodge bundle, taken to be zero in rank zero. Consider a finite map~$\pi:X\to
Y$ of degree~$r\ge2$ between nodal families of genera~$g$ and~$h$, with~$f_X=f_Y\circ\pi$.
Fix~$N\ge1$ pairwise disjoint marks~$s_i$ on~$Y$, with~$2h-2+N>0$.

We call the diagram admissible under the following conditions. The map is \'etale away from the
marks and nodes of~$Y$. Above~$s_i$ its local form in relative coordinates is~$z=w^e$, with
constant multiset~$\mathcal E_i$ of indices in each fibre. The inverse image of the nodes consists
precisely of the nodes of~$X$. At each point over a node~$y$ of thickness~$a_y$ the local equations
are
\begin{equation}\label{eq:admissible}
 \xi\eta=t^{a_y},\qquad uv=t^{a_y/e},\qquad \xi=u^e,\quad \eta=v^e,\qquad e\mid a_y\,.
\end{equation}
Let~$\mathcal E_y$ be the multiset of indices at the points above~$y$. Each multiset counts
repeated indices separately and includes indices equal to one. The sum of its entries is~$r$.

Over a mark this follows directly from the local power maps. At a node, choose a point in the
smoothing annulus near the node on a nearby fibre. Each chart above the node supplies~$e$ preimages
by~\eqref{eq:admissible}, and properness excludes further preimages as the point tends to the node.
Put
\begin{equation*}
 W(\mathcal E)=\sum_{e\in\mathcal E}(e-1/e),\qquad W_i=W(\mathcal E_i),\qquad W_y=W(\mathcal E_y)\,.
\end{equation*}

All sums indexed by~$y$ run over the nodes of all fibres of~$Y$. A node is separating if
normalizing the fibre at that node disconnects it. Let~$\mathcal N_i$ consist of the separating
nodes for which the side containing~$s_i$ has arithmetic genus zero and carries no other mark.
Define
\begin{equation*}
 B_i=\sum_{y\in\mathcal N_i} a_y,\qquad
 \psi_i=\deg s_i^*\omega_{Y/B}\qquad (1\le i\le N)\,.
\end{equation*} Choose a finite set~$A\subset B$ containing the singular values of both families
and assume~$d=2g(B)-2+|A|>0$.

Write~$\mathcal N=\bigcup_{i=1}^N\mathcal N_i$ for the set of nodes cutting off a rational tail
with a single mark. Here a rational tail is a connected subcurve of arithmetic genus zero meeting
its complement at one node.

\begin{mainthm}[Hodge degrees of admissible covers]\label{thm:hodge}
For an admissible diagram as above,
\begin{equation}\label{eq:hodge}
 12(\lambda_X-r\lambda_Y)+\sum_{y\notin\mathcal N} a_y W_y
 \le d\sum_{i=1}^N W_i\,.
\end{equation}
Equality holds precisely when~$\psi_i-B_i=d$ for every~$i$ with~$W_i>0$. If~$h=0$ and every
nontrivial ramification index at a mark is at least a fixed real number~$a\ge2$, then
\begin{equation}\label{eq:speed}
 \frac{2\lambda_X}{d}
 \le \frac{(1+1/a)(g+r-1)}{3}
       -\frac{1}{6d}\sum_{y\notin\mathcal N} a_y W_y\,.
\end{equation}
For every fixed~$r$ there are cyclic covers of unbounded genus attaining~\eqref{eq:speed}
with~$a=r$, both with zero and with positive node sum.
\end{mainthm}

The weight at a node in~$\mathcal N_i$ equals the weight at~$s_i$. Section~\ref{sec:hodge} proves
the resulting cancellation and both inequalities. Section~\ref{sec:cyclic} gives the equality
examples. In~\eqref{eq:speed} the denominator includes all bad values of the diagram. In the next
theorem it is computed on the original family, even when the covering map is initially defined only
on the geometric generic fibre.

\paragraph{Galois covers of the line.}
Fix an integer~$r\ge2$. Let~$\mathcal G_r$ consist of non-isotrivial semistable fibrations~$f:X\to
B$ for which the geometric generic fibre admits a finite Galois map of degree~$r$ to the projective
line. We use semistable to mean a nodal family as above, with no stability requirement on the
components. Non-isotriviality means that the smooth fibres vary in isomorphism class. Write~$g=g_f$
for their genus, $S_f\subset B$ for the set of singular values of~$f$ and
\begin{equation*}
 d_f=2g(B)-2+|S_f|,\qquad
 L_f=\frac{2\lambda_X}{d_f}\quad(d_f>0).
\end{equation*}
We follow Bieri~\cite[\S1]{Bieri} in calling~$L_f$ the speed. The gonality of a smooth curve is the
least degree of a nonconstant map to the projective line over the algebraically closed ground
field. Let~$\mathcal C_r\subset\mathcal G_r$ consist of those fibrations whose geometric generic
fibre has gonality~$r$ and admits a \emph{cyclic} map of degree~$r$ to the line.

\begin{mainthm}[Fixed Galois degree]\label{thm:galois}
Let~$p$ be the least prime divisor of~$r$. For every~$f\in\mathcal G_r$ one has~$d_f>0$ and
\begin{equation}\label{eq:galois}
 L_f\le \frac{p+1}{3p}(g_f+r-1)\,.
\end{equation}
For either~$\mathcal F=\mathcal G_r$ or~$\mathcal F=\mathcal C_r$,
\begin{equation}\label{eq:asymptotic}
 \lim_{G\to\infty}\ \sup_{\substack{f\in\mathcal F\\g_f\ge G}}\frac{L_f}{g_f}
 =\frac{p+1}{3p}\,.
\end{equation}
The lower bound is attained in the limit by relatively minimal fibrations with smooth total space.
\end{mainthm}

Here relatively minimal means that no fibre contains a smooth rational curve of
self-intersection~$-1$. Section~\ref{sec:original} proves~\eqref{eq:galois}. The key is to extend
the covering after base changes unramified away from~$S_f$. In Section~\ref{sec:mixed} a fixed
number of totally ramified points forces gonality~$r$ while the remaining branch points have
inertia of order~$p$. This proves~\eqref{eq:asymptotic}. The Galois hypothesis is retained
throughout, including in the assertion about gonality.

\paragraph{Heights at a fixed degree.}
Return to the notation of Theorem~\ref{thm:height}. Fix integers~$r,m\ge2$ with~$m(1-1/r)>1$ and
distinct nonzero complex numbers~$c_1,\ldots,c_m$. Take~$Y$ to be the blowup
of~$\PP^1_z\times\PP^1_t$ at~$(0,0)$ and~$(\infty,\infty)$, with base~$B=\PP^1_t$. Let~$D$ be the
strict transform of the reduced union
\begin{equation}\label{eq:fixedmodel}
 z=0,\qquad z=\infty,\qquad z^r=c_jt\quad(1\le j\le m).
\end{equation}
For each integer~$b\ge1$ put
\begin{equation}\label{eq:Pb}
 P_b=m\bigl(b-\lceil b/r\rceil\bigr)+\id_{\{b\equiv1\bmod r\}},
\end{equation}
where~$\id$ denotes the indicator.

\begin{mainthm}[Optimal error at fixed degree]\label{thm:fixed}
For the fixed pair~$(Y,D)$ in~\eqref{eq:fixedmodel} and every horizontal map~$x:C\to Y$ as in
Theorem~\ref{thm:height} with~$\deg(f\circ x)=b$,
\begin{equation}\label{eq:fixedheight}
 H\le 2g(C)-2+|E|+2P_b\,.
\end{equation}
For each~$b$ there are maps with~$C=\PP^1$, birational onto their images, attaining equality
with~$H\to\infty$. In particular~$2P_b$ is the least possible additive constant even for algebraic
points of degree exactly~$b$ over~$\CC(t)$.
\end{mainthm}

Theorem~\ref{thm:height} gives~$2bm(1-1/r)$ for this error. For example, if~$r=5$, $m=3$ and~$b=6$,
the error drops from~$144/5$ to~$26$. Section~\ref{sec:examples} proves Theorem~\ref{thm:fixed} by
optimizing over the partitions of~$b$ at the two bad values and constructing a rational curve
realizing both optima at once.

\paragraph{Relation to earlier work.}
Bieri~\cite[p.~1874]{Bieri} asks how closely the speed of a semistable fibration can approach the
Arakelov bound. Theorem~\ref{thm:galois} determines the optimal asymptotic ratio~$L_f/g_f$ for each
fixed Galois degree over the line. Section~\ref{sec:original} discusses the comparison in degree
two.

For geometric heights, Liu, Zhang and Zhang~\cite[Theorem~1.3]{LZZ} give an inequality with
coefficient~$1+\varepsilon$ and a correction for zeros of the differential away from the divisor.
Theorem~\ref{thm:height} retains the full genus term with coefficient one. It makes the error
explicit on the chosen model. The function~$\ell_p$ records the lengths of unmarked rational tails,
while~$F_p$ records the vertical divisor created by resolving nodes. The latter contribution can be
positive even when all the resolved sections are disjoint.

For Hodge degrees, Jarvis and Kimura~\cite[Corollary~5.7]{JK} give a representation-valued formula
for admissible group covers of stable pointed curves. In the cyclic case over pointed rational
curves, Fedorchuk's formula~\cite[Proposition~3.1, (3.1)]{Fed} already exhibits the weights above.
Fix a generator of the cyclic group of order~$r$ and write the local monodromy as its~$k$th power,
$0\le k<r$. In the notation of that formula, $k$ is the marked weight or the sum of the weights on
one side of a node, taken modulo~$r$. At a node either branch gives the same~$c=\gcd(r,k)$, since
switching branches negates~$k$ modulo~$r$. There are~$c$ points of index~$e=r/c$ over the given
branch value. The coefficient for~$12\lambda$ has absolute value~$(r^2-c^2)/r=c(e-1/e)$, with
positive sign at a mark and negative sign at the boundary. Section~\ref{sec:hodge} follows the
intersection method of van der Geer and Kouvidakis~\cite[\S4]{GK} for Hurwitz spaces over rational
curves. We give the calculation for a varying target of arbitrary genus, without a group action,
and express the difference between the two sides of~\eqref{eq:hodge} as a sum of nonnegative terms.

\section{The boundary twist at a marked section}\label{sec:twist}

Let~$f_Z:Z\to B$ be a nodal family of genus~$h$ with~$N\ge1$ pairwise disjoint marks,
where~$2h-2+N>0$. Let a finite set~$A\subset B$ contain the singular values and
put~$d=2g(B)-2+|A|$. Fix a mark~$s$. Its normal line is~$L=s^*T_{Z/B}$, since the differential of
the section splits the tangent sequence along its image. Thus
\begin{equation*}
 \psi=\deg s^*\omega_{Z/B}=-\deg L=-s^2\,.
\end{equation*}
Use the node set~$\mathcal N_i$ of Section~\ref{sec:main} for this family with~$s=s_i$. Its
contribution at~$p\in A$ is~$b_p(s)=\sum_{y\in\mathcal N_i\cap Z_p} a_y$. Thus~$B_i=\sum_{p\in
A}b_p(s_i)$.

\begin{prop}\label{prop:twist}
The corrected degree~$\Psi=\psi-\sum_{p\in A} b_p(s)$ satisfies
\begin{equation}\label{eq:psi}
 |\Psi|\le \max(d,0)\,.
\end{equation}
If~$d>0$, cut~$B\setminus A$ into pairs of pants (three-holed spheres). There is a
number~$\theta_s(P)\in[-1,1]$ on each piece, independent of its choice of tangent frame, with
\begin{equation}\label{eq:pants}
 \Psi=\sum_P\theta_s(P),\qquad d-\Psi=\sum_P(1-\theta_s(P))\,.
\end{equation}
In particular, $\Psi=d$ if and only if every piece has~$\theta_s(P)=1$ for one such decomposition.
This then holds for every decomposition.
\end{prop}

\begin{proof}
\emph{The coefficient on a framed fibre.}
Replace the distinguished point of a smooth fibre by its circle of oriented tangent rays and remove
the other~$N-1$ marks. Denote the resulting surface by~$\Sigma$ and its boundary circle
by~$\partial$. Let~$G=\operatorname{Mod}(\Sigma,\partial)$ be the group of isotopy classes of
orientation-preserving diffeomorphisms fixing~$\partial$ pointwise. The group allows puncture
permutations. The positive (right-handed) boundary Dehn twist~$T_0$ is central because every such
diffeomorphism preserves the isotopy class of a boundary-parallel circle.

To see that~$T_0$ is nontrivial, fix~$o\in\partial$. The twist acts on~$\pi_1(\Sigma,o)$ by
conjugation by the boundary word or its inverse, as a path from~$o$ into the interior acquires a
turn around~$\partial$. The group is free of rank~$2h+N-1\ge2$. In a free basis the boundary word
is, up to inversion, a product of~$h$ handle commutators and~$N-1$ puncture loops. This reduced
word is nontrivial and the free group has trivial centre.

By Feller, Hubbard and Turner~\cite[Proposition~12 and Corollary~14]{FHT} the Dehn twist
coefficient~$c:G\to\mathbb R$ satisfies
\begin{equation*}
 c(T_0)=1,\qquad c(a^j)=j c(a),\qquad
 |c(ab)-c(a)-c(b)|\le1
 \quad(a,b\in G,\ j\in\mathbb Z)\,.
\end{equation*}
An essential arc here is a path from~$o$ to a point of~$\partial$, possibly~$o$ itself, that is not
homotopic into~$\partial$ relative to its endpoints. If a class fixes such an arc up to this
homotopy, its coefficient is zero. Indeed, a positive coefficient would move every such class
strictly to the right, and the same criterion applies to the inverse. The defect bound applied
twice to~$ba^jb^{-1}$, followed by division by~$j$ and passage to the limit, gives conjugacy
invariance. Applying the bound to~$a^jb^j$ gives additivity when~$a$ and~$b$ commute.

For~$h=0$ the fibre~$\Sigma$ is a disk with~$N-1$ punctures. Thus~$G=\mathrm{Br}_{N-1}$ is the
braid group, and~$T_0$ is its positive full twist~\cite[\S\S3 and~8]{FHT}. The labels give pure
braids. A braid supported on a subdisk missing a puncture fixes an arc around that puncture, so~$c$
vanishes on the standard subgroup~$\mathrm{Br}_{N-2}$. For~$N-1\ge3$ this and~$c(T_0)=1$
characterize the fractional Dehn twist coefficient among homogeneous quasimorphisms of defect at
most one~\cite[Theorem~1]{Feller}. The surface proof includes~$N-1=2$.

\emph{Changing the frame.}
On a connected open set~$U\subset B\setminus A$ a nowhere-zero frame~$u$ of~$L$ parametrizes the
boundary by the rays of~$e^{i\varphi}u$. Local smooth trivializations respecting this
parametrization and all marks exist by transporting in coordinate disks at the marks and extending
the velocity fields to the fibre. With a reference fibre at~$b_0\in U$ they give
\begin{equation*}
 \rho_u:\pi_1(U,b_0)\longrightarrow G,\qquad c_u(\gamma)=c(\rho_u(\gamma))\,.
\end{equation*}
We compose paths and maps in the order in which the rightmost factor acts first. Changing the
identification of the reference fibre conjugates the representation. Thus~$c_u$ is well defined on
oriented free loops.

A positive turn of the frame rotates the inner circle of an annulus once, with the rotation
tapering to zero at the outer circle. Write~$T_0^\epsilon$ for this return map,
with~$\epsilon\in\{1,-1\}$ fixed by the transport convention. For another frame~$v$, lift the
argument of~$v/u$ along~$\gamma$ to a real function. Interpolating its rotation across the annulus
changes the initial identification by a conjugacy and leaves one boundary twist per full turn.
Hence, writing~$\sim$ for conjugacy and~$\operatorname{wind}$ for the degree of the normalized
ratio in the unit circle,
\begin{equation}\label{eq:wind}
 \rho_v(\gamma)\sim T_0^{\epsilon\,\operatorname{wind}_\gamma(v/u)}\rho_u(\gamma),
 \qquad c_v(\gamma)-c_u(\gamma)=\epsilon\,\operatorname{wind}_\gamma(v/u)\,.
\end{equation}
The second equality uses centrality and additivity on commuting elements.

\emph{A peripheral loop.}
Take a counterclockwise loop about~$p\in A$ and a frame extending across its disk. Outside small
node annuli the family is smoothly trivial over the disk with its framed marks. One obtains such a
trivialization by lifting radial paths in the product coordinates at the annulus ends and the
marks, then extending the lifts by a partition of unity on the compact complement. At~$\xi\eta=t^a$
one turn of~$t$ gives~$a$ twists on the annulus. The annuli are disjoint, so their twists commute.

Cut along a single vanishing circle, leaving all other nodes smoothed. The cut separates exactly
when its edge disconnects the graph. The genera of the resulting sides agree with the graph genera,
since smoothing a spanning tree joins the components and each remaining edge adds a handle. If the
cut separates and the side containing~$\partial$ has genus zero and no other marks, that side is an
annulus. Take the~$\eta$-side to be this side. At the inner end of the plumbing annulus,
keeping~$\eta$ fixed makes~$\xi=t^a/\eta$ turn positively~$a$ times, while the outer end is fixed
in~$\xi$. The angular coordinate there is~$-\arg\eta$ up to an additive constant for fixed~$t$. It
has the same direction as the positive angle about the mark, since the two ends of the intervening
annulus have opposite induced orientations. Thus the return map is~$T_0^{\epsilon a}$, of
coefficient~$\epsilon a$.

Every other twist fixes an essential arc. For a nonseparating circle, join~$o$ to one of the two
new ends after cutting, go around that end and return along the joining path. After regluing and
filling the punctures the loop represents a nonseparating circle up to conjugacy, so it cannot be
homotoped into the boundary. For a separating circle the side of~$\partial$ has a handle or another
puncture. A loop through a handle has nonzero homology after filling the punctures. A loop around a
puncture is conjugate to a free generator, whereas a nonzero power of the boundary word has
cyclically reduced length at least~$4h+N-1>1$. In each case the path can be chosen away from the
support of the twist. Additivity now gives the peripheral coefficient~$\epsilon b_p(s)$.

\emph{Summation.}
For~$d>0$ remove open disks at~$A$ and cut the remaining surface into pairs of pants~$P$. Euler
characteristic gives~$d$ pieces. On each choose a frame~$u_P$, possible since a compact surface
with nonempty boundary retracts to a graph. Orient the boundary circles oppositely to the induced
orientations, so a puncture loop is positive. Define
\begin{equation*}
 \theta_s(P)=-\epsilon\sum_{\gamma\subset\partial P}c_{u_P}(\gamma)\,.
\end{equation*}
The three loops can be based and ordered with product one. Homogeneity for inverses and the defect
bound give~$|\theta_s(P)|\le1$. The three winding numbers of a frame change sum to zero,
so~\eqref{eq:wind} proves independence.

Include the removed disks with extending frames. Index all pieces by~$Q$ and on every cut circle
choose a common frame~$v$. Write~$\partial^+ Q$ for the induced orientation and~$\partial^- Q$ for
its reverse. The two occurrences of each circle have opposite orientations, including when both
occur on the same piece. The coefficients for~$v$ therefore cancel. Equation~\eqref{eq:wind} gives
\begin{equation*}
 \sum_Q\sum_{\gamma\subset\partial^- Q} c_{u_Q}(\gamma)
 =\epsilon\sum_Q\sum_{\gamma\subset\partial^+ Q}\operatorname{wind}_\gamma(v/u_Q)
 =\epsilon\deg L\,.
\end{equation*}
For the last equality extend the prescribed boundary frames over each piece with isolated zeros.
The sum of their indices is the degree of the resulting line bundle~$L$. The disk terms on the left
sum to~$-\epsilon\sum_p b_p(s)$. Removing them and multiplying by~$-\epsilon$
proves~\eqref{eq:pants}.

If~$d\le0$, add smooth punctures to make~$d=0$ when necessary. For a twice-punctured sphere the
remaining annulus has one frame and opposite boundary coefficients, so the same index calculation
gives~$\Psi=0$. For a closed torus remove one disk. The boundary monodromy for a frame on the
complement is a commutator~$[a,b]=aba^{-1}b^{-1}$ up to inversion and is central, since the disk
frame gives the identity. Every commutator has absolute coefficient at most one by conjugacy
invariance. Centrality implies~$[a^j,b]=[a,b]^j$, so this coefficient vanishes. The index
calculation again gives~$\Psi=0$.
\end{proof}

For a local illustration, blow up the point of~$s$ on a smooth fibre over~$p\in A$. The strict
transform has self-intersection~$s^2-1$. The exceptional curve carries only this mark and meets the
old fibre once at a node of thickness one. Thus~$\psi$ and~$b_p(s)$ both increase by one. Repeating
the operation leaves~$\Psi$ and~$d$ fixed while~$\psi$ grows without bound.

\section{Local terms for a horizontal divisor}\label{sec:height}

We prove Theorem~\ref{thm:height}. The local calculation takes place in two stages. Resolving the
nodes determines a vertical part of the pulled-back divisor. Separating the resulting sections then
determines which parts of their contact orders survive in the cotangent degree.

\subsection*{Resolving a split fibre}

The normalization of~$D$ is finite over~$D$ and its composite map to~$B$ is proper with finite
fibres, hence finite~\cite[Tags~0BXR and~02LS]{Stacks}. On a disk over~$p$ the map on each
normalized branch has the form~$t=w^a$ in a suitable local parameter~$w$. If~$a\mid k$, the
substitutions~$w=\zeta u^{k/a}$ with~$\zeta^a=1$ give the branches on~$t=u^k$, including their
values at the centre. Summing over the branches gives the~$n$ sections used in
Section~\ref{sec:main}.

At an original node~$\xi\eta=t$ the new equation is~$\xi\eta=u^k$. Its resolution inserts a chain
of~$k-1$ rational curves. The charts indexed by~$0\le j<k$ have coordinates~$A_j,B_j$ satisfying
\begin{equation}\label{eq:chart}
 u=A_jB_j,\qquad \xi=u^j A_j,\qquad \eta=u^{k-j-1} B_j\,.
\end{equation}
For~$k=1$ this is the original chart. For~$k\ge2$ blow up the singular point as in~\cite[Tag~0CDB,
Example~55.14.1]{Stacks}. The~$\xi$- and~$\eta$-charts give~$j=0,k-1$, respectively. In
the~$u$-chart the equation becomes~$(\xi/u)(\eta/u)=u^{k-2}$. For~$k=2$ both factors are units and
this chart lies in the other two. For~$k\ge3$ induction gives the remaining charts. On successive
charts~$B_j A_{j+1}=1$ on the overlap. This construction by point blowups is projective and also
works for a self-node. In relative differentials~$d\xi/\xi=dA_j/A_j=-dB_j/B_j$, so the pullback of
the relative dualizing line acquires no exceptional divisor.

Each section lifts uniquely through these blowups. The pullback of the ideal of a centre is a
nonzero principal ideal on the disk, so the universal property of the blowup applies. A section
cannot hit a node of the resolved family since~$A_jB_j=u$ excludes simultaneous vanishing.
If~$\xi=u^j U$ with~$U$ a unit and~$0<j<k$, the section meets the component at~$j/k$ with
coordinate~$A_j=U(0)$.

A further power base change of degree~$l$ subdivides each step of the chain into~$l$ steps,
by~\eqref{eq:chart}. It leaves positions unchanged and multiplies intersection orders at smooth
points by~$l$. Indeed these orders are orders of differences of relative coordinates. Any two
splittings admit a common power refinement. Changing a root permutes the labels, and changing the
parameter multiplies it by a unit with a local holomorphic root. Interchanging the two branches
reverses the interval and preserves the kernel in~\eqref{eq:F}. Thus the data are intrinsic to the
given model up to the stated choices.

\begin{lem}\label{lem:potential}
In the resolved pullback of~$D$, each horizontal section has multiplicity one. At position~$j/k$
the vertical multiplicity equals~$kF_p(j/k)$. The original components have vertical multiplicity
zero.
\end{lem}

\begin{proof}
The horizontal multiplicities follow from generic reducedness in characteristic zero. The original
components map onto components not in~$D$. Write~$w_0=w_k=0$ and~$w_j$ for the intervening
multiplicities along one chain. Its~$j$th exceptional curve has square~$-2$ by intersection with
the whole fibre, and the pulled-back divisor has degree zero there. Every section passing through
the component meets it transversely. Thus
\begin{equation*}
 2w_j-w_{j-1}-w_{j+1}=\#\{i:v_i\text{ lies at }j/k\text{ on this edge}\}
 \qquad(1\le j<k)\,.
\end{equation*}
The two neighbours count separately even when both are the same original component. Each summand
of~\eqref{eq:F} vanishes at the endpoints and its slope drops by one at the corresponding branch.
Hence~$kF_p(j/k)$ solves this system. The difference of two solutions is affine in~$j$ with zero
endpoints.
\end{proof}

On a segment between consecutive original or marked vertices, both~$F_p$ and~$\ell_p$ are affine.
For the latter, the other segments contribute a constant. A nonseparating segment contributes zero.
On a separating segment~$[a,b]$ the contribution at~$s$ is~$\varepsilon_a(b-s)+\varepsilon_b(s-a)$,
where~$\varepsilon_a,\varepsilon_b$ indicate whether the respective end sides have genus zero and
no marks. In particular~$\ell_p(v_i)=0$ and
\begin{equation}\label{eq:affine}
 \max_v \ell_p(v)=\max_{v\in V_p}\ell_p(v),\qquad
 \max_v(F_p+\ell_p)(v)=
 \max\left\{\max_{v\in V_p}\ell_p(v),\,\max_i F_p(v_i)\right\}.
\end{equation}

\subsection*{Following the extra mark}

At~$q\mid p$ take~$k$ also divisible by~$e_q$, so the local splitting cover factors through the
disk at~$q$. Lift~$x$ along this factorization to the resolution and write~$v$ for its position. In
a fibre coordinate write~$z_x$ for the lifted point and~$z_i$ for target~$i$ when the two meet.
Then~$m_i=k^{-1}\ord_u(z_x-z_i)$, with~$m_i=0$ for disjoint sections. The same refinement argument,
now over the disk at~$q$, applies to these numbers. Different choices of the lift to this disk are
related by a root of unity acting on~$u$ and hence by simultaneous relabelling. Set
\begin{equation}\label{eq:J}
 J_q=F_p(v)+\ell_p(v)+\sum_{i=1}^n m_i-\max_i m_i+\beta_q,\qquad
 \beta_q=
 \begin{cases}
 \alpha_p-\min_i m_i & h=0,\\
 0 & h>0.
 \end{cases}
\end{equation}
Use the same fibre definitions at good places, where~$J_q=0$ since the fibre is smooth and at most
one contact is positive. At a common point, orders of differences in a fibre coordinate give
\begin{equation}\label{eq:ultra}
 I_{ij}\ge\min(m_i,m_j)\,,
\end{equation}
with equality if the two orders differ. If one section misses the point, the same assertion holds
since its contact with the point is zero. Taking the minimum over pairs in genus zero
gives~$\alpha_p\ge\min_i m_i$, hence~$\beta_q\ge0$.

\begin{lem}\label{lem:account}
There is a connected finite cover~$\rho:C'\to C$ of degree~$M$, unramified off~$T$, and a regular
nodal family over~$C'$ with disjoint marks given by the split targets and the lifted point. Its
singular values lie in~$A'=\rho^{-1}(T)$. The corrected degree~$\Psi$ of the extra mark in
Proposition~\ref{prop:twist} satisfies
\begin{equation}\label{eq:account}
 H=\frac{\Psi}{M}+\sum_{q\in C} e_q J_q\,.
\end{equation}
\end{lem}

\begin{proof}
Over~$C\setminus T$ the pullback of~$D$ is finite \'etale. Its scheme of orderings is the locus of
pairwise distinct entries in the~$n$-fold fibre product. It is open and closed, since the diagonal
of a finite \'etale map is open and closed. Choose a connected component and normalize~$C$ in its
function field. This gives~$\rho$, with the identity cover for~$n=0$. For~$q'\mid q$
write~$k_{q'}=e_q\deg_{q'}\rho$ for the local degree over~$B$. Local splitting holds with this
degree, since each cycle of the local permutation of the branches becomes trivial.

Resolve the pulled-back family by~\eqref{eq:chart}. The lifted point and the targets are sections
on the resolution, possibly meeting one another. Write~$\psi_0$ for the cotangent degree of the
point at this stage. Pullback of the relative dualizing line and Lemma~\ref{lem:potential} give
\begin{equation*}
 \psi_0=M\deg x^*\omega_{Y/B},\qquad
 MH=\psi_0+\sum_{q'\in A'} k_{q'}\left(F_p(v)+\sum_i m_i\right).
\end{equation*}
Inside each sum we evaluate the local data at~$q=\rho(q')$ over~$p=\tau(q)$.

Blow up each point shared by at least two current marks, including the extra mark, until all are
disjoint. In a fibre coordinate~$z$ centred at the point, the substitution~$z=uz'$ decreases each
pairwise contact through the centre by one. All strict transforms stay on the smooth locus of the
morphism. The sum of pairwise orders decreases, so the process terminates. At~$q'$ the extra
section passes through exactly~$k_{q'}\max_i m_i$ centres. Each blowup through it lowers its
self-intersection by one. Its final cotangent degree is therefore
\begin{equation*}
 \psi=\psi_0+\sum_{q'\in A'} k_{q'}\max_i m_i\,.
\end{equation*}

There are now~$n+1$ marks and~$2h-2+(n+1)>0$. For the correction in Proposition~\ref{prop:twist},
first count the edges already present on the resolution. Each represents length~$1/k_{q'}$ in the
original graph. Attaching trees of blowups preserves the genus and the label distribution on either
side of each old edge. These edges contribute~$k_{q'}\ell_p(v)$.

Each new edge cuts off a tree carrying all labels through its centre, hence at least two labels.
That tree cannot carry the extra mark alone. The opposite side qualifies precisely when the tree
contains all targets and omits the extra mark, and the original genus is zero. Indeed, the tree has
genus zero, so the other side has genus~$h$. In genus zero the targets stay together for
exactly~$k_{q'}\alpha_p$ blowups, the minimum of their pairwise orders. The extra mark accompanies
all of them for the first~$k_{q'}\min_i m_i$ of these blowups. Each new edge retains its partition
of the labels after subsequent blowups. We conclude that
\begin{equation*}
 \Psi=\psi-\sum_{q'\in A'}k_{q'}\bigl(\ell_p(v)+\beta_q\bigr)\,.
\end{equation*}
Subtracting from~$MH$ leaves~$k_{q'}J_q$ at~$q'$. Since~$\sum_{q'\mid q}k_{q'}=Me_q$ and~$J_q=0$
off~$T$, division by~$M$ proves~\eqref{eq:account}.
\end{proof}

\subsection*{The local maximum}

\begin{prop}\label{prop:max}
Fix~$p\in S$. Let~$x$ range over analytic map germs from a smooth pointed disk~$(C,q)$ to~$Y$
over~$p$, with image not contained in~$D$ and~$t\circ f\circ x$ of finite positive order~$e_q$.
With~$\id$ denoting the indicator function, set
\begin{equation}\label{eq:local}
 U_q=J_q+\frac{\id_{\{x(q)\notin D\}}}{e_q}\,.
\end{equation}
Then~$K_p$ is the maximum of~$U_q$ over such germs of arbitrary positive local degree.
\end{prop}

\begin{proof}
If~$x(q)\notin D$, both the vertical multiplicity and all~$m_i$ vanish. The first term in the
maximum defining~$K_p$ suffices by~\eqref{eq:affine}. If~$x(q)\in D$ but all~$m_i$ vanish, the
point can have met~$D$ at a node before resolution. In this case~$U_q=F_p(v)+\ell_p(v)+\alpha_p$.
Use the second equality in~\eqref{eq:affine}, noting that~$\sum_{j\ne i} I_{ij}\ge\alpha_p$ at
every target.

Otherwise choose~$i$ maximizing~$m_i>0$. Then~$v=v_i$ and~$\ell_p(v)=0$. If~$\beta_q=0$,
inequality~\eqref{eq:ultra} gives~$\sum_{j\ne i}m_j\le\sum_{j\ne i}I_{ij}$. If~$\beta_q>0$,
all~$m_j$ are equal to a common~$m<\alpha_p$, since unequal orders with one minimal would
contradict~\eqref{eq:ultra}. Now
\begin{equation*}
 \sum_{j\ne i}m_j+\beta_q=(n-2)m+\alpha_p
 \le(n-1)\alpha_p\le\sum_{j\ne i}I_{ij}\,.
\end{equation*}
This proves the upper bound in all cases.

For the first value in~\eqref{eq:K} take an unramified section germ through a smooth point
outside~$D$ on a maximizing original component. For the value indexed by~$i$, perturb the target
section~$i$ on the splitting cover by~$u^a$ in a smooth fibre coordinate, choosing an
integer~$a>k\max_{j\ne i} I_{ij}$. Composing with the resolution and base-change maps gives a germ
of local degree~$k$. Its image in the original model hits~$D$. We have~$m_i=a/k$ and~$m_j=I_{ij}$
for~$j\ne i$. In genus zero~$\min_{j\ne i} I_{ij}=\alpha_p$, since if all those orders
exceeded~$\alpha_p$ every pair would have larger order. Thus~$\beta_q=0$ and this germ gives
exactly the indicated value.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:height}]
Logarithmic Riemann--Hurwitz gives~$2g(C')-2+|\rho^{-1}(T)|=M d_T$, since~$\rho$ is unramified
off~$T$. Put~$d_T^+=\max(d_T,0)$. Since~$\sum_{q\mid p}e_q=b$ and~$|T|-|E|=\sum_{p\in S}\sum_{q\mid
p}\id_{\{x(q)\notin D\}}$, Lemma~\ref{lem:account} shows that the right side of~\eqref{eq:height}
minus~$H$ equals
\begin{equation}\label{eq:loss}
 \left(d_T^+-\frac{\Psi}{M}\right)+
 \sum_{p\in S}\sum_{q\mid p}e_q(K_p-U_q)\,.
\end{equation}
The terms are nonnegative by Propositions~\ref{prop:twist} and~\ref{prop:max}. For~$d_T>0$ the
first is the sum of the pants deficits divided by~$M$. For~$d_T\le0$ it is zero. Thus equality
holds exactly when each~$U_q$ equals~$K_p$ and, for~$d_T>0$, each pants contribution~$\theta_s(P)$
at the extra mark equals one.
\end{proof}

\section{Sharpness and heights at fixed degree}\label{sec:examples}

The local maximum in Proposition~\ref{prop:max} allows a different germ at every bad value. We give
examples where a single map realizes the full sum. In the five examples below~$B=\PP^1_t$
and~$C=\PP^1_u$, with~$t=u$ unless another map is specified. On~$\PP^1_z\times\PP^1_t$ bidegrees
are in the order~$(z,t)$, so the pullback of~$\OO(a,b')$ has degree~$a\deg z+b'\deg\tau$. The
relative dualizing line on this product is~$\OO(-2,0)$. All unions of targets are reduced.
Write~$\mu_j=\{\zeta\in\CC:\zeta^j=1\}$ for every integer~$j\ge1$.

\begin{ex}[Several clusters over one value]\label{ex:rows}
On~$\PP^1_z\times\PP^1_t$ fix an integer~$m\ge2$. Take the~$2m+2$ targets
\begin{equation*}
 0,\quad\infty,\quad \zeta,\quad t\zeta\quad(\zeta\in\mu_m)
\end{equation*}
and the section~$z=t^k$ for any integer~$k\ge2$. This is a varying configuration since it
includes~$0,\infty,1,t$. At zero the moving points and the zero section meet transversely in pairs,
costing~$m$. Reciprocation gives the same cost at infinity. At each~$t\in\mu_m$ there are~$m$
disjoint transverse pairs, costing one in total. Thus~$\sum K_p=3m$.

The divisor has bidegree~$(2m+2,m)$, in the order~$(z,t)$, so~$H=2mk+m$. The hit set is
\begin{equation*}
 E=\{0,\infty\}\cup\mu_{mk}\cup\mu_{m(k-1)},\qquad
 |E|=2+2m(k-1)\,,
\end{equation*}
since~$\gcd(mk,m(k-1))=m$. Here~$T=E$ and~$d_T=2m(k-1)$. This gives~$H=|E|-2+3m$. A pair of graphs
meets with total multiplicity the sum of their degrees, by the bidegree~$(1,1)$ of the diagonal.
The full pair sum is therefore~$(2m+1)m$. The ratio of the full sum to the row bound is~$(2m+1)/3$.

The equality also follows by applying the power map~$z\mapsto z^m$. The targets are the reduced
inverse image of~$0,\infty,1,t^m$ and the point maps to~$t^{mk}$. The four-target log line has
bidegree~$(2,m)$ and hence the same height~$2mk+m$. The hit set is unchanged, and the moving
target~$t^m$ contributes contact~$m$ at each end and one at each of the~$m$ roots of unity.
\end{ex}

\begin{ex}[The cost of missing a ramified target]\label{ex:miss}
On the same product take~$D$ given by~$z^m=t$ together with~$z=1$, for~$m\ge2$. At~$0$ and~$\infty$
the~$m$ branches have mutual contact~$1/m$ and miss the constant target. Thus~$\alpha_p=0$, and the
largest row sum is~$(m-1)/m$. The remaining bad value is~$1$, with one transverse collision. The
first entry of~\eqref{eq:K} is one at all three places, so~$K_0=K_\infty=K_1=1$.

Take the degree-one section~$z=P(t)/Q(t)$, where
\begin{equation*}
 P(t)=(m+1)t+m-1,\qquad Q(t)=(m-1)t+m+1\,.
\end{equation*}
It misses~$D$ at both ramified values. Since~$P-Q=2(t-1)$, the only hit on~$z=1$ occurs at~$t=1$
and is already a root of~$P^m-tQ^m$. Neither~$t$ nor~$PQ$ vanishes at a root.
Using~$PQ-4m^2t=(m^2-1)(t-1)^2$ we find
\begin{equation*}
 \frac{(z^m/t)'}{z^m/t}
 =\frac{4m^2}{PQ}-\frac1t
 =-\frac{(m^2-1)(t-1)^2}{tPQ}\,.
\end{equation*}
At a root of multiplicity~$j$, the function~$z^m/t-1$ vanishes to order~$j$, so the displayed
derivative ratio has order~$j-1$. Thus the root at one is triple and the others are simple. The
polynomial has degree~$m+1$, giving~$|E|=m-1$. Since~$T=E\cup\{0,\infty\}$, we have~$d_T=m-1$. The
log line has bidegree~$(m-1,1)$ and~$H=m=|E|-2+3$. The row sums alone would be short by~$2/m$.
\end{ex}

\begin{ex}[A common fractional contact]\label{ex:alpha}
Compactify the total space of~$\OO_{\PP^1}(1)$ by its infinity section~$x$, and use the affine
coordinate~$z$ in this line bundle over the finite~$t$-line. Let~$D$ have equation~$z^3=t(t-1)^2$.
In the chart~$s=1/t$ the coordinate~$z'=sz$ satisfies~$(z')^3=(1-s)^2$, so~$D$ misses~$x$
everywhere. The normal line of~$x$ is~$\OO(-1)$ by inversion of the fibre coordinate. Since~$D$
misses~$x$, the height equals the degree of the dual normal line, so~$H=1$. Here~$E$ is empty
and~$S=\{0,1\}$. After the local substitutions~$t=w^3$ at zero and~$t-1=w^3$ at one, the three
branches are respectively~$\zeta w$ and~$\zeta w^2$ times a unit common to the three branches at
each place, for~$\zeta\in\mu_3$. Thus every pair has normalized contact~$1/3$ at zero and~$2/3$ at
one. These are the two values of~$\alpha_p$. The two costs are~$4/3$ and~$5/3$, giving equality
in~\eqref{eq:height} with~$d_T=0$. Dropping~$\alpha_p$ from the first entry in~\eqref{eq:K} would
give only~$-2+1+4/3=1/3$.
\end{ex}

\begin{ex}[A divisor passing through nodes]\label{ex:nodes}
Fix integers~$r,m\ge2$ with~$m(1-1/r)>1$ and distinct constants~$c_1,\ldots,c_m\in\CC^*$. Blow
up~$\PP^1_z\times\PP^1_t$ at~$(0,0)$ and~$(\infty,\infty)$. Let~$D$ be the strict transform of the
divisor~$D_0$ of bidegree~$(mr+2,m)$ given by
\begin{equation*}
 z=0,\qquad z=\infty,\qquad z^r=c_j t\quad(1\le j\le m)\,.
\end{equation*}
At zero the chart~$y=t/z$ gives~$zy=t$ and~$z^{r-1}=c_j y$, so all~$m$ multisections pass through
the node. The inverse coordinates give the same description at infinity with constants~$1/c_j$.
There are no other bad values.

At zero the constant section~$z=0$ meets the exceptional component at~$z/t=0$ in the other chart,
while~$z=\infty$ stays on the original component. The roles reverse at infinity. Thus each end
vertex carries one constant mark. After~$t=u^r$ the other~$mr$ branches have position~$1/r$
measured in the local~$z$-coordinate at zero and its reciprocal at infinity. Their
coordinates~$z/u$ at zero are the distinct roots of~$Z^r=c_j$, with the reciprocal description at
infinity. All~$I_{ij}$, $\ell_p$ and~$\alpha_p$ vanish, but each bad value costs
\begin{equation*}
 K_p=F_p(1/r)=mr\cdot\frac1r\left(1-\frac1r\right)=m(1-1/r)>1\,.
\end{equation*}
One can also see the vertical multiplicity directly. On the open chart~$z=u Z$, $y=u^{r-1}/Z$
with~$Z$ invertible, the local equation~$\prod_j(z^{r-1}-c_j y)$ acquires the factor~$u^{m(r-1)}$.
The remaining product is nonzero at the generic point of this component, so the multiplicity
is~$m(r-1)=rF_p(1/r)$.

Let~$\Lambda=\{0,\infty\}\cup\{a:a^r=c_j\text{ for some }j\}$. Choose distinct finite
nonzero~$a,b_0\in\Lambda$. For each integer~$k\ge1$ take the lift to the blowup of the map given by
\begin{equation*}
 t=u^r,\qquad z=uG(u),\qquad G(u)=\frac{a+b_0u^k}{1+u^k}\,.
\end{equation*}
The map hits both nodes since~$z$ at zero and~$1/z$ at infinity have order one, while the base
parameter has order~$r$. Since the strict transform of~$D_0$ contains each node, both ends belong
to~$E$. Elsewhere the map hits the divisor exactly when~$G\in\Lambda$. Thus~$E=G^{-1}(\Lambda)$
and~$|E|=2+mrk$, since~$a,b_0$ each have a single preimage and every other value in~$\Lambda$
has~$k$ distinct preimages.

In particular~$T=E$ and~$d_T=mrk$. On the product the log line has bidegree~$(mr,m)$, and~$z$ has
degree~$k+1$ since the numerator and denominator have no common zero. At zero the local
equation~$z\prod_j(z^r-c_j t)$ has multiplicity~$m+1$, and inversion gives the same multiplicity at
infinity. Each exceptional curve occurs with coefficient~$1-(m+1)=-m$ in the difference between the
new log canonical class and the pullback of the old one. Its pullback to~$C$ has
multiplicity~$\min(1,r)=1$, the order of the ideal of the centre. Hence
\begin{equation*}
 H=mr(k+1)+mr-2m=mrk+2m(r-1)=|E|-2+r\sum_{p\in S}K_p\,.
\end{equation*}
This proves the last assertion of Theorem~\ref{thm:height}. The base degree remains~$r$.
Omitting~$F_p$ would make the right side too small by~$2(m(r-1)-r)>0$.
\end{ex}

\begin{ex}[A single puncture]\label{ex:low}
On the product take~$z=t$ and~$n\ge3$ targets~$t+c_i$ with distinct nonzero constants. The only
meeting value is infinity, so~$T=E=\{\infty\}$. Put~$s=1/t$. The reciprocal coordinates of the
targets are~$s/(1+c_i s)$, so each difference has leading term~$(c_j-c_i)s^2$. The log line has
bidegree~$(n-2,n)$. Thus~$H=2n-2=K_\infty$ and~$d_T=-1$. Omitting the correction would
underestimate~$H$ by one. Taking~$x$ and all targets to be pairwise distinct constant sections
gives~$T=\varnothing$. Then~$d_T=-2$ and the same calculation gives~$H=0$ and requires the
correction two.
\end{ex}

\subsection*{From a local degree to a partition}

We now keep the model of Example~\ref{ex:nodes} fixed. In the upper bound the source~$C$ is again
arbitrary. The only bad values are~$0$ and~$\infty$. We first compute the maximum at one of them
under a constraint on the total degree.

\begin{lem}\label{lem:partition}
At either bad value the maximum of~$eU_q$ in~\eqref{eq:local} for germs of local degree~$e$ is
\begin{equation}\label{eq:Ce}
 C_e=\max\{1,m(e-\lceil e/r\rceil)\}.
\end{equation}
For every~$b\ge1$ one has
\begin{equation}\label{eq:partition}
 \max_{\substack{e_1+\cdots+e_j=b\\ j\ge1,\ e_i\ge1}}\ \sum_{i=1}^j C_{e_i}=P_b\,,
\end{equation}
where the parts are integers.
\end{lem}

\begin{proof}
Use~$zy=t$ at the node above zero and the reciprocal coordinates at infinity. For a uniformizer~$u$
on the source we may take~$t=u^e$ at zero. A germ through the node has~$\ord_u z=j$ with~$0<j<e$.
Every such integer occurs, by taking~$z=u^j$ times a generic nonzero constant. The position on the
unit interval is~$j/e$. The two original vertices carry marks and every pair of target branches is
disjoint on the resolution. Consequently~$\ell_p=\alpha_p=0$ and at most one~$m_i$ is positive, so
that~$J_q=F_p(j/e)$. The node lies on~$D$. Its contribution is therefore
\begin{equation*}
 eU_q=eF_p(j/e)=m\min\{(r-1)j,e-j\}\,.
\end{equation*}
At the original vertices the contribution is at most one and equals one for a germ through a smooth
point off~$D$. Over the integer interval~$0\le j\le e$ the displayed minimum is at most~$e-\lceil
e/r\rceil$. Indeed it increases up to~$e/r$ and then decreases, and
$(r-1)\lfloor e/r\rfloor\le e-\lceil e/r\rceil$. The latter value occurs at~$j=\lceil e/r\rceil$,
an interior position when~$e\ge2$. This proves~\eqref{eq:Ce}, also for~$e=1$.

Write~$b=rQ+s$ with~$0\le s<r$. For a partition let~$u_1$ be the number of parts equal to one and put
\begin{equation*}
 \Delta=\sum_i\lceil e_i/r\rceil-\lceil b/r\rceil\ge0,\qquad
 \delta=r\lceil b/r\rceil-b.
\end{equation*}
Each singleton contributes~$r-1$ to~$r\Delta+\delta=\sum_i(r\lceil e_i/r\rceil-e_i)$.
Since~$\delta\le r-2$ unless~$s=1$, when~$\delta=r-1$, division by~$r-1$ and integrality give
\begin{equation*}
 u_1\le 2\Delta+\id_{\{s=1\}}.
\end{equation*}
Only a singleton uses the first entry in~\eqref{eq:Ce}. As~$m\ge2$,
\begin{equation*}
 \sum_i C_{e_i}=m(b-\lceil b/r\rceil)-m\Delta+u_1\le P_b.
\end{equation*}
The one-part partition works for~$s\ne1$. For~$s=1$ use~$(rQ,1)$, omitting the zero part if~$Q=0$.
\end{proof}

Since~$T$ contains a point above each end, $d_T\ge0$. In the identity~\eqref{eq:loss}, cancellation
of the terms involving~$K_p$ gives
\begin{equation*}
 H=2g(C)-2+|E|+\sum_{p=0,\infty}\ \sum_{q\mid p}e_qU_q
       -\left(d_T-\frac{\Psi}{M}\right).
\end{equation*}
The parenthesis is nonnegative and the local degrees above either end partition~$b$.
Lemma~\ref{lem:partition} proves~\eqref{eq:fixedheight}.

\subsection*{Simultaneous attainment}

Set~$C_*=\{c_1,\ldots,c_m\}$. For the rest of this section~$n\ge1$ is a free auxiliary integer,
independent of the degree of~$D$. The following auxiliary function allows the degree of the moving
point in the fibre direction to increase without changing the desired local partition.

\begin{lem}\label{lem:permutation}
For integers~$n\ge1$ and~$1\le L<r$ there is a rational function~$\Phi$ on~$\PP^1$ of
degree~$d_0=rn+L$ with the following properties. Above each of~$0,\infty$ it has one point of
index~$L$ and~$n$ points of index~$r$. Above each of~$c_1,c_2$ it has~$n$ points of index two, with
all other points unramified. There is no further ramification. In particular,
\begin{equation}\label{eq:phicount}
 |\Phi^{-1}(C_*)|=md_0-2n\,.
\end{equation}
\end{lem}

\begin{proof}
Choose standard loops about~$0,c_1,c_2,\infty$ with product one. In the symmetric group on~$d_0$
letters let~$\sigma$ have cycles of lengths~$L,r,\ldots,r$ in that order, counting the fixed letter
if~$L=1$. Between each two successive cycles transpose one letter of the first with one letter of
the second. Use distinct letters for the two neighbours of each interior cycle, possible since its
length is~$r\ge2$. Let~$\pi$ be the product of the resulting~$n$ disjoint transpositions. The tuple
\begin{equation*}
 (\sigma,\pi,\pi,\sigma^{-1})
\end{equation*}
has product one. Its action is transitive since each cycle is an orbit of~$\sigma$ and~$\pi$ joins
consecutive orbits.

The associated connected covering of the four-point complement is algebraic by the Riemann
existence theorem~\cite[Expos\'e XII, Theorem~5.1]{SGA}. Normalize the projective line in its
function field. A cycle of length~$j$ fills in by the map~$w\mapsto w^j$ on a disk. The total
ramification is~$2(d_0-n-1)+2n=2d_0-2$. Thus the source has genus zero by Riemann--Hurwitz and is a
projective line. Only~$c_1,c_2$ reduce the count over~$C_*$, by~$n$ each.
\end{proof}

\begin{proof}[Proof of the sharpness assertion in Theorem~\ref{thm:fixed}]
We construct the maps on~$\PP^1_u$. For a pair of rational functions~$(z,t)$ with~$\deg t=b$,
let~$h_0,h_\infty$ be the degrees of the pullbacks of the two exceptional curves under its lift
to~$Y$. Such a lift exists since the ideals of the two centres pull back to invertible ideals. At a
common zero of~$z,t$ the contribution to~$h_0$ is the smaller of their two orders, and likewise at
a common pole for~$h_\infty$. By the log canonical class calculation in Example~\ref{ex:nodes},
\begin{equation}\label{eq:liftedheight}
 H=m(r\deg z+b-h_0-h_\infty).
\end{equation}
Off~$t^{-1}(\{0,\infty\})$ the map hits~$D$ precisely when~$z$ is zero or infinite or~$z^r/t\in
C_*$. We treat the end fibres separately. Keep~$b=rQ+s$, $0\le s<r$.

\emph{Case~$s=0$.}
Take~$t=u^b$ and~$z=u^Q G$, where~$G=(a+b_0u^n)/(1+u^n)$ with distinct~$a,b_0$ in~$\{w:w^r\in
C_*\}$. Now~$Q\ge1$. Both ends pass through the nodes, with~$h_0=h_\infty=Q$, and~$\deg z=n+Q$. As
in Example~\ref{ex:nodes}, the hit set is~$G^{-1}(\Lambda)$,
with~$\Lambda=\{0,\infty\}\cup\{w:w^r\in C_*\}$. Therefore
\begin{equation*}
 |E|=mrn+2,\qquad H=mrn+2mQ(r-1)=|E|-2+2P_b.
\end{equation*}

\emph{Case~$2\le s<r$.}
Apply Lemma~\ref{lem:permutation} with~$L=r-s$. Choose the coordinate~$u$ so that the distinguished
zero and pole of index~$L$ are~$0$ and~$\infty$. Then~$\Phi=u^L G^r$ for a function~$G$ of
degree~$n$ which is finite and nonzero at the two ends. Indeed, after removing~$u^L$ the divisor is
a multiple of~$r$, every degree zero divisor on~$\PP^1$ is principal and the remaining constant has
an~$r$th root. Take
\begin{equation*}
 t=u^b,\qquad z=u^{Q+1}G,\qquad z^r/t=\Phi.
\end{equation*}
Since~$0<Q+1<b$, both ends hit the nodes and~$h_0=h_\infty=Q+1$. In addition to~$\Phi^{-1}(C_*)$ we
count the~$2n$ simple zeros and poles of~$G$ and the two ends. Using~\eqref{eq:phicount} and~$\deg
z=n+Q+1$, we obtain
\begin{equation*}
 |E|=md_0+2,\qquad
 H=m\bigl(r(n+Q+1)+b-2(Q+1)\bigr)=md_0+2P_b.
\end{equation*}

\emph{Case~$s=1$.}
Use Lemma~\ref{lem:permutation} with~$L=1$. Choose the source coordinate so that one point
above~$c_1$ is~$0$ and one above~$c_2$ is~$\infty$. Let~$\alpha,\beta$ be the simple zero and pole
of~$\Phi$. They are distinct from these two chosen points. For a M\"obius function~$M_0$ with
divisor~$[\alpha]-[\beta]$, we have~$\Phi=M_0G^r$ by the same divisor argument. The function~$G$
has degree~$n$ and is finite and nonzero at~$0,\infty,\alpha,\beta$. Set
\begin{equation*}
 t=u^{rQ}/M_0,\qquad z=u^QG,\qquad z^r/t=\Phi.
\end{equation*}
The degrees of~$t,z$ are~$rQ+1,n+Q$, respectively. At~$\beta,\alpha$ the base function has a simple
zero and pole, respectively, while~$z$ is finite and nonzero, so both points miss~$D$. When~$Q>0$
the points~$0,\infty$ hit the two nodes. Our choice of coordinate already includes them
in~$\Phi^{-1}(C_*)$. For~$Q=0$ they are ordinary hits away from the end fibres. In both
cases~$h_0=h_\infty=Q$ and the only additional hits are the~$2n$ zeros and poles of~$G$. Thus
\begin{equation*}
 |E|=md_0,\qquad H=m\bigl(r(n+Q)+b-2Q\bigr)=md_0+2P_b-2.
\end{equation*}

Finally, in all cases~$\deg z=n+Q+\id_{\{s\ge2\}}$. Take arbitrarily large~$n$ for which this
number is congruent to one modulo~$b$. The degree~$[\CC(u):\CC(t,z)]$ divides both~$\deg z$
and~$\deg t=b$, hence equals one. Each map is birational onto its image and the algebraic point has
degree~$b$. Formula~\eqref{eq:liftedheight} gives unbounded height.
\end{proof}

\section{Ramification and Hodge degree}\label{sec:hodge}

Each branch section contributes through its self-intersection. At a node we must compare the two
smoothing parameters in~\eqref{eq:admissible}.

For a nodal family~$f_Z:Z\to B$ write~$K_Z^{\rm rel}$ for the class of~$\omega_{Z/B}$
and~$\delta_Z$ for the sum of all node thicknesses. We compute the intersection of Cartier classes
on a normal surface by pulling them back to a resolution. Indeed, each total space is normal. It is
a hypersurface at its only possible singularities, so it satisfies Serre's depth condition~$S_2$,
and the singularities are isolated, giving~$R_1$.

The next identity is the numerical form of the relation used in~\cite[\S4, proof of
Theorem~1.1]{GK}. We include its derivation for arbitrary thicknesses and without a stability
hypothesis.

\begin{lem}\label{lem:noether}
For any nodal family in Section~\ref{sec:main},
\begin{equation}\label{eq:noether}
 12\lambda_Z=(K_Z^{\rm rel})^2+\delta_Z\,.
\end{equation}
\end{lem}

\begin{proof}
Resolving a node of thickness~$a$ as in~\eqref{eq:chart} replaces it by~$a$ nodes of thickness one.
The relative dualizing line pulls back, so its square is unchanged. By normality the pushforward of
the structure sheaf from the resolution is the original structure sheaf. The projection formula
gives the same Hodge bundle.

On the regular model put~$j=g(B)$ and write~$k$ for the fibre genus. Connectedness and reducedness
give~$(f_Z)_*\OO_Z=\OO_B$ by cohomology and base change. The fibres are Gorenstein with constant
cohomology dimensions. Relative duality~\cite[Tag~0E6N]{Stacks} identifies~$R^1(f_Z)_*\OO_Z$ with
the dual of the rank~$k$ Hodge bundle. Writing~$\chi$ for the coherent Euler characteristic, Leray
and Riemann--Roch on~$B$ give
\begin{equation*}
 \chi(\OO_Z)=\chi(\OO_B)-\chi(R^1(f_Z)_*\OO_Z)
 =(1-j)-\bigl(k(1-j)-\lambda_Z\bigr)
 =\lambda_Z+(k-1)(j-1)\,.
\end{equation*}
 The square of the absolute canonical class is~$(K_Z^{\rm rel})^2+8(k-1)(j-1)$ by expanding~$K_Z^{\rm rel}+f_Z^*K_B$. A nodal fibre has topological Euler characteristic~$2-2k$ plus its number of nodes, by normalization. Additivity and multiplicativity over the smooth bundle give~$e_{\rm top}(Z)=4(k-1)(j-1)+\delta_Z$. Substitution into the surface Noether formula~$12\chi(\OO_Z)=K_Z^2+e_{\rm top}(Z)$ proves~\eqref{eq:noether}.
\end{proof}

\begin{prop}\label{prop:hurwitz}
For the admissible map of Theorem~\ref{thm:hodge},
\begin{equation}\label{eq:hurwitz}
 12(\lambda_X-r\lambda_Y)=\sum_{i=1}^N W_i\psi_i-\sum_y a_y W_y\,.
\end{equation}
\end{prop}

\begin{proof}
The relative differential gives~$K_X^{\rm rel}=\pi^*K_Y^{\rm rel}+R$, where~$R$ has
multiplicity~$e-1$ on a branch above a section of index~$e$. At a node the logarithmic generator
pulls back to~$e\,du/u$ by~\eqref{eq:admissible}. There is no vertical ramification term. We adapt
the intersection calculation of~\cite[Lemmas~4.2--4.3 and Proposition~4.4]{GK} with the indices
kept separately.

A connected component~$Q$ of the reduced preimage of~$s_i$ maps \'etale to it, say with
degree~$l_Q$ and index~$e$. Indeed the local power maps restrict to isomorphisms along the reduced
preimage, and the index is locally constant there. The components are disjoint Cartier divisors in
the smooth locus. Since~$\pi^*s_i$ has multiplicity~$e$ along~$Q$, the projection formula gives
\begin{equation*}
 eQ^2=l_Qs_i^2=-l_Q\psi_i,\qquad
 \pi^*K_Y^{\rm rel}\cdot Q=l_Q\psi_i\,.
\end{equation*}
The second equality uses restriction to the section. Thus the contribution of~$Q$
to~$2\pi^*K_Y^{\rm rel}\cdot R+R^2$ is
\begin{equation*}
 l_Q\bigl(2(e-1)-(e-1)^2/e\bigr)\psi_i=l_Q(e-1/e)\psi_i\,.
\end{equation*}
There are~$l_Q$ entries for this component in~$\mathcal E_i$. The projection formula for Cartier
classes and~$\pi_*[X]=r[Y]$ give~$(\pi^*K_Y^{\rm rel})^2=r(K_Y^{\rm rel})^2$, even without assuming
flatness of~$\pi$ at the nodes. At~$y$ the contribution to~$\delta_X-r\delta_Y$
is~$\sum_{e\in\mathcal E_y}a_y/e-ra_y=-a_y W_y$. Apply Lemma~\ref{lem:noether} to both families.
\end{proof}

\begin{lem}[Cancellation at a rational tail]\label{lem:cancel}
For an admissible diagram as in Theorem~\ref{thm:hodge}, the sets~$\mathcal N_i$ are pairwise
disjoint. For~$y\in\mathcal N_i$ one has~$\mathcal E_y=\mathcal E_i$ as multisets. In particular,
\begin{equation}\label{eq:cancel}
 12(\lambda_X-r\lambda_Y)+\sum_{y\notin\mathcal N} a_yW_y
 =\sum_{i=1}^N W_i(\psi_i-B_i)\,.
\end{equation}
\end{lem}

\begin{proof}
If a node belonged to two different sets, the two sides would each have genus zero and one mark.
This would give~$h=0$ and~$N=2$, contrary to~$2h-2+N>0$.

Fix~$y\in\mathcal N_i$ and consider the covering of a nearby smooth fibre punctured at the marks.
In the smoothing annulus of~$y$, the preimages of a core circle have degrees given by~$\mathcal
E_y$, by~\eqref{eq:admissible}. These are the cycle lengths of its monodromy, including the fixed
points. Smoothing all other nodes on the side of~$s_i$ gives a disk with the one puncture~$s_i$.
Thus the core circle is freely homotopic to the small loop at~$s_i$, up to reversal. The power maps
at that mark give cycle lengths~$\mathcal E_i$. Neither conjugacy nor inversion changes these
lengths. This proves the multiset identity without any assumption on the group of the cover.

It follows that~$\sum_{y\in\mathcal N}a_yW_y=\sum_i W_iB_i$. Moving these terms to the right
in~\eqref{eq:hurwitz} gives~\eqref{eq:cancel}.
\end{proof}

\begin{proof}[Proof of the bounds in Theorem~\ref{thm:hodge}]
Use one pants decomposition for all sections. Subtracting the left side of~\eqref{eq:hodge} from
its right side and using Lemma~\ref{lem:cancel} and Proposition~\ref{prop:twist} gives exactly
\begin{equation}\label{eq:weighted}
 \sum_{i=1}^N W_i(d+B_i-\psi_i)
 =\sum_{i=1}^N W_i\sum_P(1-\theta_{s_i}(P))\,.
\end{equation}
All weights and all summands in the inner sums are nonnegative. Thus equality is equivalent
to~$\psi_i=d+B_i$ for all~$i$ of positive weight. If every weight is zero, the equality is
automatic.

For~$h=0$ the target Hodge bundle has rank zero. Each~$e>1$ in a smooth branch profile
satisfies~$e-1/e=(e-1)(1+1/e)\le(e-1)(1+1/a)$. Riemann--Hurwitz on the general fibre
gives~$\sum_i\sum_{e\in\mathcal E_i}(e-1)=2g-2+2r$. Division of~\eqref{eq:hodge}
by~$6d$ gives~\eqref{eq:speed}. Equality in~\eqref{eq:speed} holds precisely when equality holds
in~\eqref{eq:hodge} and every smooth branch index exceeding one equals~$a$.
\end{proof}

\section{Equality in every cyclic degree}\label{sec:cyclic}

Xing's study of equality in the Arakelov inequality for hyperelliptic fibrations~\cite{XH}
motivates these examples. We vary two sets of~$m$ branch points on a rational curve. Inertia is
trivial at pairwise collisions and has order~$r/\gcd(r,m)$ when one set coalesces.

\begin{prop}\label{prop:family}
Let~$r\ge2$ and~$m\ge3$ be integers, $c=\gcd(r,m)$, $e=r/c$ and~$\mu_m$ the group of~$m$th roots of
unity. On~$B=\PP^1_s$ put~$t=s^e$. The smooth projective models of
\begin{equation}\label{eq:family}
 w^r=\frac{z^m-1}{z^m-t^m}
\end{equation}
over~$t\notin\{0,\infty\}\cup\mu_m$ extend to an admissible diagram of Theorem~\ref{thm:hodge}. Its
source has genus~$g=(r-1)(m-1)$. With~$A$ the inverse image of the excluded set, one has
\begin{equation}\label{eq:familyvalue}
 d=em,\qquad \sum_y a_y W_y=2er(1-e^{-2}),\qquad
 \frac{2\lambda_X}{d}=\frac{m}{3}(r-1/r)-\frac{r}{3m}(1-e^{-2})\,.
\end{equation}
\end{prop}

\begin{proof}
\emph{Smooth fibres.}
Put~$q=z^m$, $y=w(q-t^m)$ and~$L=\operatorname{lcm}(m,r)$. These curves are abelian covers of
the~$q$-line branched over~$0,1,t^m,\infty$. In the notation of Wright~\cite[\S2.1 and \S4,
(4.0.1)]{Wright}, the equations with a common exponent are
\begin{equation*}
 z^L=q^{L/m},\qquad y^L=(q-1)^{L/r}(q-t^m)^{L-L/r}\,.
\end{equation*}
We take the component specified by~$z^m=q$ and~$y^r=(q-1)(q-t^m)^{r-1}$. Independent multiplication
of~$z$ and~$y$ by roots of unity of orders~$m$ and~$r$ preserves these equations.

A simple zero of the right side of~\eqref{eq:family} gives total ramification and connectedness,
for instance by Eisenstein at that point. The~$2m$ distinct zeros and poles give all the branch
points with index~$r$. Riemann--Hurwitz gives~$2g-2=-2r+2m(r-1)$ and hence~$g=(r-1)(m-1)\ge2$. The
branch configurations vary, since for~$\zeta\in\mu_m\setminus\{1\}$ the cross-ratio
of~$1,\zeta,t,t\zeta$ given by~$\zeta(1-t)^2/((1-\zeta t)(\zeta-t))$ is nonconstant. A fixed curve
of this genus has finite automorphism group and hence only finitely many cyclic quotient data with
ordered branch points.

\emph{The marked target.}
On the product of the~$z$- and~$t$-lines blow up~$(0,0)$, $(\infty,\infty)$ and the~$m^2$
points~$(\zeta,\zeta/\xi)$ with~$\zeta,\xi\in\mu_m$. The~$N=2m$ strict transforms of~$z=\zeta$
and~$z=t\xi$ are disjoint sections since the directions at each centre are distinct. The fibres
over zero and infinity each have two components carrying~$m$ marks apiece. Over a root of unity the
central component meets~$m$ tails with two marks each. Every side of every separating node carries
at least two marks, so~$B_i=0$. Each constant section has square~$0-m$ and each moving section has
square~$2-(m+2)$, using its initial normal line of degree two. After the degree~$e$ base change the
relative dualizing line pulls back, as is seen from its node generator. The resulting target~$Y$
has~$\psi_i=em$ for every mark and~$d=em$, since~$|A|=2+em$.

\emph{Normalization away from the end nodes.}
Let~$X$ be the normalization of~$Y$ in the field extension~\eqref{eq:family}. This is finite.
Indeed, where the right side is a fraction~$P/Q$ of regular functions, the element~$Qw$ satisfies
the monic equation~$(Qw)^r=PQ^{r-1}$. This gives a finite model with the required function field,
whose normalization is finite by~\cite[Tag~0BXR]{Stacks}. We may extract roots of units \'etale
locally since normalization commutes with \'etale base change~\cite[Tag~03GV]{Stacks}.

At a pair collision use~$h_0=z^m-1$ and~$\tau_0=t^m-1$ as local coordinates before blowing up. In
the charts~$h_0=\tau_0 a$ and~$\tau_0=h_0 b$ the function~$h_0/(h_0-\tau_0)$ becomes~$a/(a-1)$
and~$1/(1-b)$, respectively. Its zero and pole lie on the two strict transforms. At the
node~$h_0=b=0$ the function is a unit, and the base change is unramified there. Hence the cover
has~$r$ unramified local sheets over this node.

At zero the exceptional component away from its node has chart~$z=tZ$. The equation becomes
\begin{equation*}
 (s^{em/r}w)^r=\frac{t^mZ^m-1}{Z^m-1}\,.
\end{equation*}
Here~$em/r=m/c$ is integral. On the original component off the node the denominator
of~\eqref{eq:family} has no zero at~$t=0$, using the reciprocal coordinate for both polynomials
at~$z=\infty$. At infinity set~$z'=1/z$, $t'=1/t$, $s'=1/s$. The right side becomes
\begin{equation*}
 (t')^m\frac{(z')^m-1}{(z')^m-(t')^m}\,.
\end{equation*}
Dividing~$w$ by~$(s')^{em/r}$ reduces this end to the calculation at zero. Thus everywhere away
from the two end nodes the rescaled function is a unit off the marks, with a simple zero or pole at
a mark. Extracting a root of the unit and inverting the covering coordinate at poles gives the
local power map of index~$r$ at each mark.

\emph{The two end nodes.}
At zero use~$v=t/z$, so~$zv=s^e$. The right side of~\eqref{eq:family} is~$z^{-m}(z^m-1)/(1-v^m)$.
After inversion and removal of a unit, the local extension at either end has equation~$W^r=z^m$,
with primes suppressed at infinity. Write~$m=cm_0$. There are~$c$ factors, each equivalent after
constant rescaling to~$W^e=z^{m_0}$, where~$\gcd(e,m_0)=1$. The normalization of each factor is
\begin{equation}\label{eq:endnode}
 z=U^e,\qquad v=V^e,\qquad UV=s,\qquad W=U^{m_0}\,.
\end{equation}
Indeed, the target local analytic ring is the invariant ring
\begin{equation*}
 \CC\{z,v,s\}/(zv-s^e)=\CC\{U,V\}^{\mu_e},
 \qquad (U,V)\longmapsto(\zeta U,\zeta^{-1}V),\quad \zeta\in\mu_e\,.
\end{equation*}
Here braces denote convergent power series. Invariant monomials have exponents congruent modulo~$e$
and can be grouped by their common residue to give a sum of~$(UV)^j$ times series in~$U^e,V^e$,
for~$0\le j<e$. These residue classes also give uniqueness after reducing by~$s^e=zv$. The~$e$
conjugates of~$U^{m_0}$ are distinct, so the factor is irreducible. B\'ezout's identity
recovers~$U$ from~$W,z$ in the fraction field, and~$V=s/U$. Grouping both exponents modulo~$e$
separately gives module generators~$U^iV^j$ ($0\le i,j<e$) for~$\CC\{U,V\}$ over~$\CC\{z,v\}$.
Thus~\eqref{eq:endnode} is finite, birational and normal. The~$c$ charts exhaust degree~$ce=r$,
also for~$e=1$.

\emph{The family and its degree.}
Finiteness over~$Y$ gives projectivity over~$B$, and torsion-freeness over its local rings gives
flatness. The smooth geometrically connected generic fibre makes the finite map in Stein
factorization~\cite[Tag~03H2]{Stacks} birational, hence an isomorphism by normality of~$B$. Thus
the fibres are connected. The charts give reduced nodal fibres and verify~\eqref{eq:admissible}.
Each end contributes one node of thickness~$e$ with~$c$ indices equal to~$e$, of cost~$ec(e-1/e)$.
All other node weights vanish. With~$\lambda_Y=0$ and~$\psi_i=d=em$, Proposition~\ref{prop:hurwitz}
gives
\begin{equation*}
 12\lambda_X=2m(r-1/r)d-2er(1-e^{-2})\,.
\end{equation*}
Division by~$6d$ proves~\eqref{eq:familyvalue}.
\end{proof}

For fixed~$r$, the progressions~$m\equiv0,1\pmod r$ give~$e=1,r$, respectively. Both
attain~\eqref{eq:speed} with~$a=r$ since all marks have index~$r$ and corrected degree~$d$. The
second rules out increasing the node coefficient with the other terms fixed. For any sequence
in~\eqref{eq:speed} with~$a=r$ and~$g\to\infty$, division by~$g$ gives
\begin{equation*}
 \limsup_{g\to\infty}\frac{2\lambda_X}{dg}\le\frac{r+1}{3r}\,.
\end{equation*}
Both sequences realize this limit by~\eqref{eq:familyvalue} and~$g=(r-1)(m-1)$.

\section{Galois covers over the original smooth locus}\label{sec:original}

The speed in Theorem~\ref{thm:galois} uses only the singular fibres of~$f$. Introducing a puncture
at a smooth value would increase the denominator, even if all Hodge degrees were subsequently
divided by the degree of the base change. We construct a diagram to which Theorem~\ref{thm:hodge}
applies without this loss.

\begin{prop}\label{prop:extension}
Let~$f:X\to B$ belong to~$\mathcal G_r$ and suppose~$g_f\ge2$. Put~$U=B\setminus S_f$. Then~$d_f>0$
and there exist a finite cover~$\tau:B_2\to B$ of degree~$D$, unramified over~$U$, and an
admissible diagram~$X_2\to Y_2$ over~$B_2$ with the following properties.
\begin{enumerate}
\item The generic source is the base change of the generic fibre of~$f$. The target has genus zero,
and all nontrivial indices at the marks divide~$r$.
\item The singular values of both families are contained in~$S_2=\tau^{-1}(S_f)$. One has
\begin{equation}\label{eq:scale}
 2g(B_2)-2+|S_2|=D d_f,\qquad \lambda_{X_2}=D\lambda_X\,.
\end{equation}
\end{enumerate}
\end{prop}

\begin{proof}
\emph{The action over the smooth base.}
Fix a degree~$r$ Galois map on the geometric generic fibre with group~$G$. Over~$U$ the relative
automorphism scheme of the smooth family is finite and unramified by Deligne and
Mumford~\cite[Theorem~1.11]{DM}, since smooth curves of genus at least two are stable. In
its~$r$-fold fibre product consider the geometric generic point given by the ordered elements
of~$G$. Take the reduced closure of its image. This is integral, finite and unramified over~$U$. It
dominates~$U$, hence is flat by torsion-freeness over a smooth curve. We thus obtain a finite
\'etale cover even if the automorphism group jumps in some fibres. On it the chosen automorphisms
satisfy the group relations and remain distinct. Indeed the equalizer of two sections of a
separated unramified scheme is open and closed.

The pulled-back smooth family has quasi-projective total space. Each finite orbit therefore lies in
an affine open, so the quotient by~$G$ exists by~\cite[Expos\'e V, Proposition~1.8]{SGA}. At a
point of a smooth fibre the stabilizer acts faithfully on the tangent line. To see this, centre a
local relative coordinate at the point and average it over the stabilizer against the inverse
tangent character. Its derivative along the fibre is unchanged, and in the resulting coordinate
each element acts linearly. An element in the kernel therefore fixes a neighbourhood and is the
identity. The stabilizer is cyclic and the local quotient has coordinates~$(w,t)\mapsto(w^e,t)$,
where~$e$ is its order. The local fixed sections of its nonidentity elements coincide. After
shrinking, elements outside the stabilizer move the neighbourhood off itself. Thus the reduced
branch locus in the quotient is finite \'etale over the base, finiteness following from properness
and finite fibres. The quotient family is smooth of genus zero by the local description and
constancy of the genus.

A further finite \'etale cover orders the branch sections. Denote the composite over~$U$ by~$U_1\to
U$, taking a connected component, and its smooth completion by~$B_1\to B$.
Put~\mbox{$S_1=B_1\setminus U_1$}. The number~$N$ of branch points is at least three by
Riemann--Hurwitz, since two branch values contribute at most~$2(r-1)$. Three disjoint ordered
sections identify the quotient over~$U_1$ with~$\PP^1\times U_1$ by sending them to~$0,1,\infty$.
Indeed the first section gives a relative line bundle of degree one whose two-dimensional spaces of
sections give local projective coordinates. The normalization by three points makes these
coordinates agree on overlaps.

\emph{The branch configuration.}
If the ordered configuration were constant, the source curves would have only finitely many
isomorphism classes. For a fixed punctured sphere the monodromy is a homomorphism from a finitely
generated group to the finite symmetric group on~$r$ letters, and filling in the punctures is
unique. This finiteness forces a constant moduli map on the connected base, contrary to
non-isotriviality. Hence~$N\ge4$ and one of the remaining sections gives a nonconstant
function~$a:B_1\to\PP^1$ with~$a^{-1}(\{0,1,\infty\})\subset S_1$. In particular~$|S_1|\ge3$.
Riemann--Hurwitz gives
\begin{equation*}
 (\deg(B_1/B))d_f=2g(B_1)-2+|S_1|\ge\deg a>0\,.
\end{equation*}
Here the first equality uses the absence of ramification over~$U$, and the inequality follows by
counting the ramification above the three values.

Extend the sections to~$\PP^1\times B_1$ and blow up their shared points until they separate, as in
the proof of Lemma~\ref{lem:account}. All centres lie over~$S_1$. This gives a regular marked nodal
target~$Y_1$ without requiring contraction of any tails.

\emph{A base change at the punctures.}
Write~$\nu=|S_1|$. Send the handle generators of~$\pi_1(U_1)$ to zero in~$(\mathbb Z/r\mathbb
Z)^{\nu-1}$, the first~$\nu-1$ peripheral generators to the standard basis vectors and the last to
the negative of their sum. The unique surface relation is respected and the map is surjective. The
connected covering corresponding to its kernel is algebraic by~\cite[Expos\'e XII,
Theorem~5.1]{SGA}. Each peripheral element has order~$r$, so the completion~$B_2\to B_1$ has local
form~$t=s^r$ above each puncture. The composite~$\tau:B_2\to B$ is unramified over~$U$, proving the
first equality of~\eqref{eq:scale}.

\emph{The admissible model.}
Put~$Y_2=Y_1\times_{B_1}B_2$. Normalize it in the function field of the pulled-back source to
obtain~$X_2$. This is a field since the source is geometrically integral over the generic point.
The normalization is finite by~\cite[Tag~0AVK]{Stacks}, applied to the finite field extension over
a variety over~$\CC$. On the smooth open base and away from the branch sections the original cover
is a~$G$-torsor. Its monodromy acts on a fibre by translations in~$G$, so the order of every
monodromy permutation divides~$r$.

We describe the normalization near a puncture of~$B_1$. At an unmarked smooth point the local
complement of the central fibre has just the base loop as generator. Its monodromy becomes trivial
after~$t=s^r$. At a mark, delete also the section~$z=0$. The two commuting loops in~$z,t$ generate
the fundamental group. The base loop is killed and the cycles of the remaining permutation give
precisely the local power maps~$z=w^e$.

At a node write~$\xi\eta=t$. After removing the central fibre a sufficiently small neighbourhood
has coordinates~$(\xi,t)$ with
\begin{equation*}
 0<|\xi|<\varepsilon,\qquad 0<|t|<\varepsilon|\xi|\,.
\end{equation*}
The region of logarithmic absolute values is convex, so the two angular loops generate~$\mathbb
Z^2$. After the base change, rotation of~$s$ at fixed~$\xi$ has trivial monodromy. Each orbit of
length~$e\mid r$ of the~$\xi$-loop gives the covering
\begin{equation*}
 \xi=u^e,\qquad \eta=v^e,\qquad uv=s^{r/e}.
\end{equation*}
Indeed on the complement it is obtained by adjoining an~$e$th root of~$\xi$, with~$v=s^{r/e}/u$.
This displayed model is finite and normal, as its only possible singularity is an isolated
hypersurface singularity.

These local comparisons determine the normalization across the deleted loci. Both the algebraic
normalization after analytification and the displayed models are finite normal analytic covers,
with every component dominating the local target. Normality and finiteness pass to analytifications
by~\cite[Expos\'e XII, Propositions~2.1 and~3.2]{SGA}. Restriction of finite normal covers of a
normal analytic space to the complement of a nowhere dense closed analytic subset is fully
faithful~\cite[Expos\'e XII, Proposition~5.3]{SGA}. Thus the isomorphisms on the complements and
their inverses extend. The charts prove admissibility, flatness and reducedness of the nodal
fibres. Projectivity follows from finiteness over~$Y_2$ and connectedness from Stein factorization,
as in Section~\ref{sec:cyclic}.

\emph{The Hodge degree.}
The base change~$X\times_B B_2$ has Hodge degree~$D\lambda_X$ by base change for the relative
dualizing line and cohomology and base change. The fibre dimensions of~$H^0(\omega)$
and~$H^1(\omega)$ are~$g_f$ and one. Resolving the nodes of this base change and of~$X_2$ preserves
both Hodge bundles by the proof of Lemma~\ref{lem:noether}. The resulting smooth surfaces are
birational over~$B_2$ and have a common resolution by point blowups~\cite[Tag~0C5S]{Stacks}. For a
blowup~$\rho$ of a smooth surface at a point, $\rho_*\omega_{\rm new}=\omega_{\rm old}$ for the
absolute canonical lines. A regular two-form pulls back without poles and a form off the centre
extends across that point on the smooth surface. Tensoring with the inverse canonical line from the
base and pushing forward preserves the direct image of the relative dualizing line at each step.
This proves the second equality of~\eqref{eq:scale}.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:galois}]
For~$g_f\ge2$ apply Theorem~\ref{thm:hodge} to Proposition~\ref{prop:extension}, with~$A=S_2$.
Every nontrivial index at a mark divides~$r$ and is therefore at least~$p$. Take~$a=p$
in~\eqref{eq:speed} and discard the nonnegative node correction. The left side is~$L_f$
by~\eqref{eq:scale}.

There is no non-isotrivial family of genus zero. For genus one we give the argument separately,
since the automorphism scheme used above need not be finite. If~$d_f\le0$, the universal cover
of~$U$ is~$\CC$ or~$\PP^1$. On this cover a symplectic basis of fibre homology gives a holomorphic
period ratio in the upper half-plane, independent of the scale of a local holomorphic differential.
Its transform to the unit disk is constant by Liouville's theorem or compactness. This would make
the smooth genus one curves isomorphic. Hence~$d_f>0$.

Resolve any thick nodes, preserving~$\lambda_X$ and~$S_f$. With~$F=f^{-1}(S_f)$ reduced, the exact
sequence
\begin{equation*}
 0\longrightarrow f^*\Omega_B^1(\log S_f)
 \longrightarrow \Omega_X^1(\log F)
 \longrightarrow \omega_{X/B}\longrightarrow0
\end{equation*}
follows at the nodes from~$dt/t=d\xi/\xi+d\eta/\eta$. Put~$\mathcal H=f_*\omega_{X/B}$. The
connecting map after pushforward is
$\mathcal H\to\mathcal H^\vee\otimes\Omega_B^1(\log S_f)$ by relative duality. If it vanished, a
generator of~$\mathcal H$ on a small disk in~$U$ would lift to a holomorphic one-form on the
inverse image. Its restriction to every fibre is nowhere zero, so its kernel maps isomorphically to
the pullback of the base tangent line. The horizontal lift of a coordinate vector field then has a
holomorphic flow for a uniform short time along a compact fibre. This identifies neighbouring
fibres, contradicting non-isotriviality. The nonzero map of line bundles gives~$2\lambda_X\le d_f$.
For~$g_f=1$ the right side of~\eqref{eq:galois} is~$r(p+1)/(3p)\ge1$.
\end{proof}

For~$r=2$, inequality~\eqref{eq:galois} reads~$L_f\le(g_f+1)/2$. This is incompatible with the
existence assertion in Bieri~\cite[Theorem~1.4]{Bieri}. For instance, in genus two the value~$8/5$
stated there exceeds the upper bound~$3/2$. The comparison uses the same
speed~\cite[p.~1874]{Bieri}. Every smooth hyperelliptic curve of genus at least two admits a degree
two Galois map to the line, and~\eqref{eq:scale} uses exactly the singular values of the original
fibration.

\section{Optimality with prescribed gonality}\label{sec:mixed}

In Section~\ref{sec:cyclic} every branch value has inertia of order~$r$. To reach the bound of
Theorem~\ref{thm:galois} we retain a fixed number of these values and give all the others inertia
of the smallest possible nontrivial order. We first explain why retaining just a few totally
ramified values controls gonality.

\begin{lem}\label{lem:gonality}
Let~$z:F\to\PP^1$ be a degree~$r\ge2$ map from a smooth connected projective curve over an
algebraically closed field of characteristic zero. If there are at least~$2k$ distinct values over
which~$z$ is totally ramified, with~$k\ge r$, then~$F$ has gonality~$r$.
\end{lem}

\begin{proof}
Suppose a nonconstant map~$u:F\to\PP^1$ has degree~$d'<r$. Let~$Z$ be the normalization of the
image of~$(z,u)$ and~$D'$ the degree of~$F\to Z$. The induced projections have degrees~$R=r/D'$
and~$E=d'/D'$, with~$1\le E<R$. Over each of the specified values the first projection still has a
single point, necessarily of index~$R$. Riemann--Hurwitz gives
\begin{equation*}
 g(Z)\ge1-R+k(R-1)=(k-1)(R-1).
\end{equation*}
The image has bidegree~$(E,R)$ on~$\PP^1\times\PP^1$. Adjunction gives arithmetic
genus~$(E-1)(R-1)$, an upper bound on~$g(Z)$. This contradicts~$k\ge r>E$ and~$R>1$. Passing to~$Z$
here allows the two functions to have a common intermediate cover.
\end{proof}

\begin{cor}\label{cor:total}
Suppose~$f\in\mathcal G_r$ and~$g_f\ge2$. If the degree~$r$ Galois map is totally ramified at every
branch value, then
\begin{equation*}
 L_f\le\frac{r+1}{3r}(g_f+r-1).
\end{equation*}
Equality occurs in~$\mathcal C_r$ for every genus~$(r-1)(m-1)$ with~$m\ge3$ divisible by~$r$. In
particular, for prime~$r$ the bound in~\eqref{eq:galois} is attained in these genera.
\end{cor}

\begin{proof}
The construction in Proposition~\ref{prop:extension} preserves the branch indices, so we can
use~$a=r$ in~\eqref{eq:speed}. To attain equality take Proposition~\ref{prop:family} with~$r\mid
m$. The target has nodes over every value of~$A$ and the source has nodes above them. Since the
source is smooth away from~$A$, its singular set is exactly~$A$. Now~$e=1$
in~\eqref{eq:familyvalue}, giving equality. The~$2m$ totally ramified values imply gonality~$r$ by
Lemma~\ref{lem:gonality}.
\end{proof}

For composite~$r$ the coefficient in Corollary~\ref{cor:total} is strictly smaller than the one in
Theorem~\ref{thm:galois}. We now vary the indices to attain the latter asymptotically.

Fix~$r\ge2$, write~$p$ for its least prime divisor, and set
\begin{equation*}
 \ell=r/p,\qquad k=2r.
\end{equation*}
Choose an integer~$m>k$ divisible by~$r$ and a subset~$A_0\subset\mu_m$ of cardinality~$k$. Define
\begin{equation*}
 a_\zeta=\begin{cases}1&\zeta\in A_0,\\ \ell&\zeta\notin A_0,\end{cases}
 \qquad
 W_\Delta=r-\frac{\gcd(r,\ell-1)^2}{r}.
\end{equation*}
Let~$B_m$ be the smooth projective model of~$v^r=t^m-1$. Over its function field take the smooth
projective curve given by
\begin{equation}\label{eq:mixedcurve}
 w^r=\prod_{\zeta\in\mu_m}
       \left(\frac{z-\zeta}{z-t\zeta}\right)^{a_\zeta}.
\end{equation}

\begin{prop}\label{prop:mixed}
The curve~\eqref{eq:mixedcurve} has a relatively minimal regular semistable model~$f_m:X_m\to B_m$
belonging to~$\mathcal C_r$. Its singular values are precisely the inverse images
of~$\{0,\infty\}\cup\mu_m$ under~$t:B_m\to\PP^1$. Its invariants are
\begin{align}
 g_{f_m}&=1-r+k(r-1)+(m-k)(r-\ell),\qquad d_{f_m}=mr,\label{eq:mixedgenus}\\
 L_{f_m}&=\frac13\left[
 k\left(r-\frac1r\right)+(m-k)\ell\left(p-\frac1p\right)
 -\frac{k(m-k)}{m}W_\Delta\right].\label{eq:mixedspeed}
\end{align}
\end{prop}

\begin{proof}
\emph{The smooth fibres.}
At~$t\notin\{0,\infty\}\cup\mu_m$ the zeros and poles in~\eqref{eq:mixedcurve} are pairwise
distinct. A simple zero gives geometric connectedness by Eisenstein's criterion. The degree~$r$ map
is cyclic, with local index~$r/\gcd(r,a_\zeta)$ at both~$\zeta$ and~$t\zeta$. In particular
the~$2k$ values from~$A_0$ are totally ramified. The others have index~$p$ and each has~$\ell$
preimages. Riemann--Hurwitz gives the genus in~\eqref{eq:mixedgenus}, and Lemma~\ref{lem:gonality}
gives the gonality. The ordered configuration has the same nonconstant cross-ratio as in
Section~\ref{sec:cyclic}. Since the genus is at least two, finiteness of the automorphism group of
a fixed curve again proves non-isotriviality.

\emph{The base and target.}
A simple zero of~$t^m-1$ shows that~$B_m$ is connected and~$t$ has degree~$r$. The map is totally
ramified over the~$m$ roots and unramified elsewhere, including infinity since~$r\mid m$.
Let~$S_m=t^{-1}(\{0,\infty\}\cup\mu_m)$. Then
\begin{equation}\label{eq:mixedbase}
 2g(B_m)-2=-2r+m(r-1),\qquad |S_m|=m+2r.
\end{equation}
Pull the blown-up marked target of Section~\ref{sec:cyclic} back from the~$t$-line to~$B_m$, and
denote the result by~$Y_m$. Before this base change every marked section has
self-intersection~$-m$. Consequently each~$\psi_i=rm$. The target nodes have thickness one above
the two ends and thickness~$r$ above roots of unity.

\emph{The normalization.}
Normalize~$Y_m$ in~\eqref{eq:mixedcurve}. We check the local forms, since distinct weights can
produce nontrivial inertia over a pair collision. Write~$a_*=\sum_{\zeta}a_\zeta=k+(m-k)\ell$,
divisible by~$r$. At the end~$t=0$ put~$y=t/z$. The right side of~\eqref{eq:mixedcurve} at the node
is
\begin{equation*}
 z^{-a_*}\prod_{\zeta\in\mu_m}
 \left(\frac{z-\zeta}{1-y\zeta}\right)^{a_\zeta}.
\end{equation*}
The product is a unit there, and the vertical factor is an~$r$th power. On the exceptional
chart~$z=tZ$ the factor is~$t^{-a_*}$. At infinity, writing~$z'=1/z$ and~$t'=1/t$ changes each
ratio to~$t'(z'-\zeta^{-1})/(z'-t'\zeta^{-1})$. The extra power~$(t')^{a_*}$ is removable. Thus all
end nodes have trivial inertia.

A collision is indexed by an ordered pair~$(\zeta,\xi)\in\mu_m^2$ at~$t_0=\zeta/\xi$, where the
sections~$z=\zeta$ and~$z=t\xi$ meet. Choose a local base coordinate~$s$ such
that~$\xi(t-t_0)=s^r$. At the node put~$x=z-\zeta$ and~$y=s^r/x$. The two special factors give, up
to a unit,
\begin{equation*}
 x^{a_\zeta-a_\xi}(1-y)^{-a_\xi},\qquad xy=s^r.
\end{equation*}
On the chart~$x=s^r Z$ the vertical factor~$s^{r(a_\zeta-a_\xi)}$ is also an~$r$th power. On the
original components away from the blowup centres the generic vertical order is zero after the
indicated end rescaling. Off the nodes only the marked zeros and poles remain. At such a mark,
after extracting a unit and inverting if necessary, the local equation is~$w^r=x^{a_\zeta}$.
Factoring by~$\gcd(r,a_\zeta)$ gives the disjoint power maps of the stated indices.

At a collision node put~$\delta=|a_\zeta-a_\xi|$, $c=\gcd(r,\delta)$ and~$e=r/c$. If~$\delta=0$
there are~$r$ unramified sheets. Otherwise we obtain~$W^r=x^\delta$ after inverting if necessary
and extracting a unit. Each of the~$c$ factors, after a constant rescaling, has normalization
\begin{equation}\label{eq:mixednode}
 x=U^e,\qquad y=V^e,\qquad UV=s^c,\qquad W=U^{\delta/c}.
\end{equation}
Indeed the chart is normal and finite over~$xy=s^r$, since the coordinates are integral and the
monomials~$U^iV^j$ with~$0\le i,j<e$ generate over the target. Its degree is~$e$ by adjoining~$U$
and using the~$e$ automorphisms~$(U,V)\mapsto(\eta U,\eta^{-1}V)$ for~$\eta\in\mu_e$. The field
generated by~$W$ over the target contains~$U$ by~$\gcd(e,\delta/c)=1$, and~$V=s^c/U$. This proves
the assertion and accounts for the entire degree. As in Proposition~\ref{prop:extension}, finite
normality identifies these charts with the normalization. We have an admissible diagram with
connected nodal source fibres.

\newpage

\emph{Relative minimality and the singular values.}
Before resolving the source, let~$F$ be the normalization of a component of a special fibre above a
target component~$T$. Write~$D_F$ for the degree of~$F\to T$, $n_F$ for the number of node branches
on~$F$ and~$a_T$ for the number on~$T$. At each mark~$i$ on~$T$ the index~$e_i$ is constant over
that mark. Riemann--Hurwitz on~$F$ gives
\begin{equation}\label{eq:component}
 2g(F)-2+n_F
 =D_F\left(-2+a_T+\sum_{i\text{ on }T}(1-1/e_i)\right).
\end{equation}
Indeed above a node branch the ramification contribution plus the number of points equals~$D_F$.

At an end the parenthesis is at least~$m/2-1>0$. Above a root of unity it is~$m-2>0$ on the central
component and~$1-1/e_1-1/e_2\ge0$ on a tail with two marks of indices~$e_1,e_2$. Thus every
rational component meets the rest in at least two branches, allowing two when both indices are two.
Resolving the thick source nodes inserts only chains of rational components with two attachments.
On the resulting regular surface a smooth rational component has square equal to the negative of
its number of attachments, by intersection with the full reduced fibre. Hence there is no
vertical~$(-1)$-curve. Every target node has a source node over it, and resolution replaces such a
node by one or more nodes. Off~$S_m$ the source is smooth. Thus this regular model has singular
set~$S_m$ itself and~\eqref{eq:mixedbase} gives~$d_{f_m}=mr$.

\emph{Counting the weights.}
There are~$2k$ marks of weight~$r-1/r$ and~$2(m-k)$ of weight~$\ell(p-1/p)$. A pair with one label
in~$A_0$ and one outside contributes node weight~$c(e-1/e)=W_\Delta$, with~$\delta=\ell-1$. There
are~$2k(m-k)$ such ordered pairs and each corresponding target node has thickness~$r$. All other
node weights vanish. When~$\ell=1$ the two groups of marks have the same index and~$W_\Delta=0$.
Resolution preserves the Hodge degree, so Proposition~\ref{prop:hurwitz} gives
\begin{equation*}
 12\lambda_{X_m}
 =2mr\bigl[k(r-1/r)+(m-k)\ell(p-1/p)\bigr]
      -2rk(m-k)W_\Delta.
\end{equation*}
Division by~$6mr$ proves~\eqref{eq:mixedspeed}.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:asymptotic}]
The upper bound follows from~\eqref{eq:galois} after division by~$g_f$, uniformly for~$g_f\ge G$.
In Proposition~\ref{prop:mixed}, $k$ is fixed as~$m$ increases through multiples of~$r$.
Thus~$k(m-k)/m$ is bounded, whereas the genus grows linearly in~$m$. The leading terms
in~\eqref{eq:mixedgenus} and~\eqref{eq:mixedspeed} give
\begin{equation*}
 \lim_{\substack{m\to\infty\\r\mid m}}\frac{L_{f_m}}{g_{f_m}}
 =\frac{\ell(p-1/p)}{3(r-\ell)}
 =\frac{p+1}{3p}.
\end{equation*}
The examples lie in~$\mathcal C_r\subset\mathcal G_r$, so the lower bound holds for both classes.
\end{proof}

\newpage
\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify
calculations, and draft and revise the manuscript. The author takes full responsibility for the content
of this paper.

\begingroup
\linespread{1.00}
\endgroup

\medskip
\noindent\begin{minipage}{\textwidth}
\small\raggedright
\textbf{Yexu Xing}\\
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par


\small
\begin{thebibliography}{99}
\addcontentsline{toc}{section}{References}
\setlength{\itemsep}{3.5pt plus 1pt}
\raggedright

\bibitem{Bieri}
M.~Bieri, \emph{On fibrations approaching the Arakelov equality}, Math. Z. \textbf{300} (2022),
1873--1903. \doi{10.1007/s00209-021-02847-y}. \arx{2010.11011v2}.

\bibitem{DM}
P.~Deligne and D.~Mumford, \emph{The irreducibility of the space of curves of given genus}, Publ.
Math. Inst. Hautes \'Etudes Sci. \textbf{36} (1969), 75--109. \doi{10.1007/BF02684599}.

\bibitem{Fed}
M.~Fedorchuk, \emph{Cyclic covering morphisms on~$\overline M_{0,n}$}, preprint (2011),
\arx{1105.0655v2}.

\bibitem{Feller}
P.~Feller, \emph{The slice-Bennequin inequality for the fractional Dehn twist coefficient}, J.
Inst. Math. Jussieu \textbf{24} (2025), 273--289. \doi{10.1017/S1474748024000276}. Numbering as in
\arx{2204.05288v2}.

\bibitem{FHT}
P.~Feller, D.~Hubbard and H.~Turner, \emph{The Dehn twist coefficient for big and small mapping
class groups}, J. Lond. Math. Soc. (2) \textbf{112} (2025), e70251. \doi{10.1112/jlms.70251}.
Numbering as in \arx{2308.06214v2}.

\bibitem{GK}
G.~van der Geer and A.~Kouvidakis, \emph{The Hodge bundle on Hurwitz spaces}, Pure Appl. Math. Q.
\textbf{7} (2011), 1297--1308. \doi{10.4310/PAMQ.2011.v7.n4.a10}. Numbering as in
\arx{1010.3335v3}.

\bibitem{SGA}
A.~Grothendieck et al., \emph{Rev\^etements \'etales et groupe fondamental} (SGA~1), Documents
Math\'ematiques \textbf{3}, Soci\'et\'e Math\'ematique de France, Paris, 2003. Expos\'es V and XII.
\arx{math/0206203v2}.

\bibitem{JK}
T.~J.~Jarvis and T.~Kimura, \emph{A representation-valued relative Riemann--Hurwitz theorem and the
Hurwitz--Hodge bundle}, preprint (2009), \arx{0810.2488v3}.

\bibitem{LZZ}
K.~Liu, L.~Zhang and S.~Zhang, \emph{A curvature proof of Vojta's geometric height inequality},
preprint (2026), \arx{2612.33126v1}.

\bibitem{Stacks}
The Stacks Project Authors, \emph{The Stacks Project}, Tags \stag{02LS}, \stag{03GV}, \stag{03H2},
\stag{0AVK}, \stag{0BXR}, \stag{0C5S}, \stag{0CDB} and~\stag{0E6N}.

\bibitem{Wright}
A.~Wright, \emph{Schwarz triangle mappings and Teichm\"uller curves: Abelian square-tiled
surfaces}, J. Mod. Dyn. \textbf{6} (2012), 405--426. \doi{10.3934/jmd.2012.6.405}. Numbering as in
\arx{1203.2683v3}.

\bibitem{XH}
Y.~Xing, \emph{A sharp Arakelov inequality and nongeodesic maximizers for hyperelliptic
fibrations}, preprint (2026), \href{https://hexagonmath.org/2612.07741v1}{Hexagon 2612.07741v1}.
\end{thebibliography}
\end{document}